\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{enumitem,booktabs,microtype}
\usepackage[hmargin=27mm,vmargin=27mm]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{
  pdftitle={Transcendence of Periodic-Directive Arnoux-Rauzy Words over Algebraic Bases},
  pdfauthor={Chunqing Liu; Chuyu Liu},
  pdfsubject={Transcendence for periodic Arnoux-Rauzy directives in arbitrary algebraic complex bases},
  pdfkeywords={Arnoux-Rauzy words; periodic directives; transcendence in algebraic bases; balanced pairs; pure discrete spectrum; Schmidt Subspace Theorem; 11J81; 11J87; 37B10; 68R15}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\A}{A}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\DeclareMathOperator{\Irr}{Irr}

\DeclareMathOperator{\Par}{Par}

\numberwithin{equation}{section}
\makeatletter
\renewcommand{\@setkeywords}{\textit{Keywords:}\enspace\@keywords\@addpunct.}
\renewcommand{\@setsubjclass}{\textit{MSC 2020:}\enspace\@subjclass\@addpunct.}
\makeatother

\title[Periodic-directive Arnoux--Rauzy transcendence]{Transcendence of Periodic-Directive Arnoux--Rauzy Words over Algebraic Bases}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{}
\keywords{Arnoux--Rauzy words; periodic directives; transcendence in algebraic bases; balanced pairs; pure discrete spectrum; Schmidt Subspace Theorem}
\subjclass[2020]{Primary 11J81; Secondary 11J87, 37B10, 68R15}

\begin{document}
\begin{abstract}
Let $u$ be the standard Arnoux--Rauzy word generated by a nonempty
periodic directive containing every letter of a finite alphabet of
size at least two. We prove that, for every nonconstant integer
coding $d$ and every algebraic $\beta\in\mathbb C$ with $|\beta|>1$,
the absolutely convergent series
$\sum_{j\ge0}d(u_j)\beta^{-(j+1)}$ is transcendental over $\mathbb Q$.
The coding may identify letters or take negative values, and the
base may be nonreal. The proof separates sparsity of symbolic
discrepancies from non-vanishing of their numerical evaluations.
A weighted contraction gives the strict Pisot spectrum of the
period matrix; actual tiling coincidences yield termination for
the specified one-letter return. A normalized word evaluation
prevents all balanced-pair contributions from cancelling. We then
locate two surviving contributions in actual shifted words on one
infinite subsequence and apply a fixed-base version of the
Subspace Theorem argument of Kebis, Luca, Ouaknine, Scoones, and
Worrell. The locked main theorem and its sufficient proof
interfaces have been formalized in Lean~4.36.0; the frozen proof
export passed kernel checking and independent Nanoda replay.
\end{abstract}
\maketitle

\section{Introduction}
\label{sec:introduction}

Let $A$ be a finite alphabet. For $c\in A$, the left Arnoux--Rauzy
morphism is defined on letters by
\[
 L_c(c)=c,\qquad L_c(b)=cb\quad(b\ne c),
\]
and extended to finite words by concatenation. A finite directive
$p=a_1\cdots a_r$ is \emph{covering} if every letter of $A$ occurs in $p$.
Throughout this paper, composition is read from right to left:
\begin{equation}\label{eq:composition}
 \varphi=L_{a_1}\circ\cdots\circ L_{a_r}.
\end{equation}
The periodic object is the infinite directive $ppp\cdots$, not the
infinite word produced by the morphism.

\begin{theorem}\label{thm:main}
Let $A$ be any finite alphabet with $|A|\ge2$, let
$p=a_1\cdots a_r$ be a nonempty covering directive, and put
$\varphi=L_{a_1}\circ\cdots\circ L_{a_r}$.
There is a unique infinite word $u=u_0u_1\cdots$ for which
$\varphi^n(a_1)$ is a prefix for every $n\ge0$.
For every nonconstant map $d:A\to\mathbb Z$ and every algebraic number
$\beta\in\mathbb C$ with $|\beta|>1$, the series
\begin{equation}\label{eq:main-series}
 \alpha=\sum_{j=0}^{\infty}d(u_j)\beta^{-(j+1)}
\end{equation}
converges absolutely and is transcendental over $\mathbb Q$.
\end{theorem}

Neither injectivity nor positivity is imposed on $d$. The base may be
nonreal; it need not be Pisot and need not be the Perron eigenvalue of
$\varphi$. The phrase ``algebraic number'' here means algebraic over
$\mathbb Q$, with the chosen embedding into $\mathbb C$. No choice of
conjugate is implicit.

The main obstruction is cancellation. Pure discrete spectrum provides
translations for which differences occupy a small fraction of a long
word. But a nonempty interval of different symbols may have zero
evaluation in an algebraic base. A coding can already identify distinct
symbols, and further cancellation can occur between different positions.
Thus sparse symbolic differences alone do not give the nonzero terms
needed in a transcendence argument.

Our two principal observations address these issues separately.
The real tiling geometry of the substitution gives a finite system of
balanced pairs for one specified return. Iterating this system makes the
total length of the remaining differences small. An elementary invariant
of word evaluation then shows that their evaluations cannot all vanish:
when the current images $W_b$ are changed by right composition with
$L_c$, the differences between the normalized values of $W_i$ and $W_c$
are multiplied by nonzero scalars. The initial normalized values are
nonconstant precisely because $d$ is nonconstant. This argument works
after fixing any $0<|\beta^{-1}|<1$.

There is a further step between this invariant and a Diophantine
criterion. A nonzero formal word pair must occur as an actual interval
in the comparison of $u$ with a shift of itself. We construct that
occurrence and use recurrence of the \emph{appearing} balanced-pair
sequence to obtain two separated nonzero intervals on the same infinite
subsequence of levels. No primitivity of the balanced-pair substitution
is assumed. Finally, two applications of the number-field Subspace
Theorem, with an intervening gap argument, exclude an algebraic value
of \eqref{eq:main-series}.

\subsection{Relation to earlier transcendence results}
Transcendence of ordinary integer-base expansions defined by
Arnoux--Rauzy words predates the present problem. Ferenczi and Mauduit
treated the low-complexity cases including three-letter Arnoux--Rauzy
words \cite{FM}; Risley and Zamboni proved the result for every finite
alphabet \cite[Theorem~I.5, p.~170; Section~VI]{RZ}, without a periodic
directive assumption. The complexity theorem of Adamczewski and Bugeaud
\cite[Theorem~1]{AB} gives a broader obstruction to algebraic irrational
numbers with low-complexity ordinary integer-base expansions. These
integer-base results also cover nonperiodic Arnoux--Rauzy directives.

Kebis, Luca, Ouaknine, Scoones, and Worrell developed a criterion for
algebraic bases in their conference paper \cite{KLOSW24}, including
Sturmian and Tribonacci applications. Their journal article
\cite{KLOSW} distinguishes echoing from strongly echoing sequences.
Theorem~5.1 there gives a transcendental-or-$\mathbb Q(\beta)$ dichotomy;
Theorem~6.1 gives outright transcendence under the stronger condition;
Theorem~7.1 establishes that condition for the $k$-Bonacci words.
Section~8 asks about strongly echoing periodic-directive Arnoux--Rauzy
words. We use the number-theoretic architecture of their Section~6
after fixing the base, and prove the particular non-vanishing statements
needed for that base. We do not assert their uniform strong-echoing
property.

The closest general comparison is the work of Seo and Steiner
\cite{SeoSteiner}. Their Theorem~1.3 applies to arbitrary finite
alphabets of algebraic numbers, primitive recurrent unimodular
directive sequences, and all words in the associated subshift, under
the hypothesis that the associated collection is a tiling by compact
sets. In the dendric case it gives transcendence for every algebraic
complex base of modulus greater than one. Their Corollary~2.1 concerns
Arnoux--Rauzy words on arbitrary alphabets under that geometric
hypothesis; Corollary~2.3 gives the three-letter purely periodic case
as one application of the general theorem.
Theorem~\ref{thm:main} imposes no additional compact-tiling hypothesis
for covering periodic directives of any alphabet size, and permits
several letters of the original alphabet to receive the same integer
value. Identifying letters does not automatically transfer the
hypotheses of that theorem to the coded word. Conversely, the
Seo--Steiner theorem allows algebraic digits and nonperiodic directives
under its stated hypotheses, and applies throughout the subshift.
These latter extensions lie outside the statement of
Theorem~\ref{thm:main}.

The spectral argument is closely related to the Pisot matrix theorem
of Avila and Delecroix \cite[Theorem~1 in the arXiv version]{AD}.
We give the weighted contraction for the actual matrices used here.
For the real return, we use the fixed Liu--Liu spectral and coincidence
interfaces \cite{LiuLiu}. The related general pure-discrete-spectrum
theorem is described in \cite{LiuLiuHexagon}; the specified-prefix
argument needed here is proved below. Sirvent and Solomyak's overlap and balanced-pair theorems
\cite[Theorems~4.1(a) and~5.6]{SS} explain the classical framework, but
are not being invoked in the formal proof as an unproved general
equivalence. The precise separation of mathematical background and
formal dependencies is recorded in Appendix~\ref{app:formalization}
and in the accompanying correspondence table.

\subsection{The word and the convergent series}
We first dispose of two existence issues in the statement. This also
fixes the indexing and the meaning of the limit without appealing to
a pre-existing symbolic model.

\begin{lemma}\label{lem:prefix-limit}
Every $\varphi(b)$ begins with $a=a_1$ and contains every letter of $A$.
The words $\varphi^n(a)$ form a strictly increasing sequence of prefixes,
with $|\varphi^n(a)|\ge n+1$. They therefore define a unique infinite
word $u$, and $\varphi(u)=u$.
\end{lemma}
\begin{proof}
Every $L_c$ is non-erasing and preserves every letter already present.
Its image of a nonempty word contains $c$: either $c$ was already
present, or the first letter receives $c$ as a prefix. Applying this
observation successively through a covering directive proves the
assertion about the letters in $\varphi(b)$. The outermost $L_a$ makes
every image begin with $a$.

In particular, $\varphi(a)=av$ for a nonempty word $v$, since another
letter must occur. Non-erasure and preservation of concatenation give
\[
 \varphi^{n+1}(a)=\varphi^n(a)\varphi^n(v),
 \qquad |\varphi^n(v)|\ge1.
\]
These identities prove the prefix and length assertions. Define $u_j$
as the $j$th letter of $\varphi^j(a)$, with positions starting at zero.
Nestedness makes this definition consistent with every longer
iterate, and any word with all the specified prefixes has these same
letters. Finally, every finite prefix of $u$ lies in some
$\varphi^n(a)$; its image lies in $\varphi^{n+1}(a)$. These images have
unbounded length, so $\varphi(u)=u$.
\end{proof}

\begin{lemma}\label{lem:absolute-convergence}
For any map $d:A\to\mathbb Z$, any word $u\in A^{\mathbb N}$, and any
$\beta\in\mathbb C$ with $|\beta|>1$, the series
\eqref{eq:main-series} is absolutely convergent. If
$B=\max_{b\in A}|d(b)|$, then
\[
 \sum_{j\ge0}|d(u_j)\beta^{-(j+1)}|\le\frac{B}{|\beta|-1}.
\]
\end{lemma}
\begin{proof}
The summand is bounded by $B|\beta|^{-(j+1)}$, and the resulting
geometric series has the displayed sum.
\end{proof}

For finite words $U,V$, concatenation is denoted by $UV$ and length by
$|U|$. The population vector $\Par(U)\in\mathbb Z^A$
counts the occurrences of each letter. The incidence matrix convention
is
$M_{bc}=\#\{\text{occurrences of }b\text{ in }\varphi(c)\}$, so that
$\Par(\varphi(U))=M\Par(U)$.
Symbolic positions are indexed from zero. An interval $[l,r]$ denotes
the integer positions $l,l+1,\ldots,r$; a prefix $u[0,k)$ has the
half-open convention and length $k$. Physical tile lengths will always
be denoted by a roof vector $\ell$, and are not identified with word
lengths.


\section{The Pisot matrix and the prescribed real return}
\label{sec:spectral}

Throughout this section, $a=a_1$ and
$\varphi=L_{a_1}\circ\cdots\circ L_{a_r}$ are as in
Theorem~\ref{thm:main}.  Put $q=|\A|$.  For a finite word $W$, its population
vector is
\[
 \Par(W)=\bigl(|W|_b\bigr)_{b\in\A}\in\Z^{\A}.
\]
We use column incidence matrices:
$M_{bc}=|\varphi(c)|_b$, so that
$\Par(\varphi(W))=M\Par(W)$.  This convention fixes the order of all matrix
products below.

\begin{lemma}\label{sp:word-matrix}
Every word $\varphi(b)$ contains every letter, begins with $a$, and ends
with $b$.  In particular, $M$ is strictly positive and $\varphi$ is primitive
and nonerasing.  If $C_c$ is the identity matrix with row $c$ replaced by
ones, then
\[
 M=C_{a_1}\cdots C_{a_r},\qquad \det M=1.
\]
The limit $u=\lim_n\varphi^n(a)$ exists, is fixed by $\varphi$, and is
uniformly recurrent.
\end{lemma}

\begin{proof}
An elementary substitution $L_c$ retains every letter already present in
a word and inserts $c$ into the image of every nonempty word.  Apply this
observation through the period, in its specified order.  The outermost
substitution is $L_a$, which makes every nonempty image begin with $a$;
every $L_c$ preserves the final letter.  Thus each $\varphi(b)$ contains
all $q$ letters and has length at least $q\ge2$.

The column incidence of $L_c$ is $C_c$.  It is obtained from the identity
by adding all other rows to row $c$, so its determinant is one.  Incidence
matrices multiply in the same order as the substitutions, proving the
matrix assertions.

Since $\varphi(a)$ begins with $a$ and has length at least two, the words
$\varphi^n(a)$ form nested prefixes with lengths tending to infinity.
Their limit is a fixed point.  If a finite factor $W$ of $u$ occurs in
$\varphi^m(a)$, then it occurs in $\varphi^{m+1}(b)$ for every letter $b$,
because $a$ occurs in $\varphi(b)$.  The decomposition
$u=\varphi^{m+1}(u)$ into words of bounded length therefore gives a bound
on the gaps between occurrences of $W$.
\end{proof}

\subsection{A strict contraction for the full period}

The Pisot conclusion is the Arnoux--Rauzy part of
Avila--Delecroix~\cite[Theorem~1]{AD}.  We give the strict estimate needed
here explicitly, including complex eigenvalues.  In particular, the
estimate is $|\zeta|<1$ for every non-Perron eigenvalue; the weaker
Perron--Frobenius inequality $|\zeta|<\lambda$ would not suffice.

For $\mu\in\R^{\A}$ and $z\in\C^{\A}$ define the bilinear pairing
\[
 \mathcal B(\mu,z)
 =\left(\sum_b\mu_b\right)\left(\sum_bz_b\right)
   -\sum_b\mu_bz_b.
\]
There is no complex conjugation in this expression.

\begin{lemma}\label{sp:strict-row}
Suppose that $q\ge2$, $\mu_b>0$ for all $b$, and
$\mathcal B(\mu,z)=0$.  If $H>0$ and $|z_b|\le H$ for all $b$, then
\[
 \left|\sum_bz_b\right|<H.
\]
\end{lemma}

\begin{proof}
Let $m=\min_b\mu_b>0$ and $S=\sum_b\mu_b$.  The pairing identity gives
\[
 (S-m)\sum_bz_b=\sum_b(\mu_b-m)z_b.
\]
Here $S-m>0$, all coefficients on the right are nonnegative, and
$0\le S-qm<S-m$.  Consequently
\[
 \left|\sum_bz_b\right|
 \le \frac{S-qm}{S-m}H<H.
\]
\end{proof}

For a directive word $p=c_1\cdots c_s$, write
$M_p=C_{c_1}\cdots C_{c_s}$, and let $p^{\mathrm{rev}}=c_s\cdots c_1$.
The empty product is the identity.  Direct calculation gives
\begin{equation}\label{sp:pairing-reversal}
 \mathcal B(C_c\mu,z)=\mathcal B(\mu,C_cz),\qquad
 \mathcal B(M_{p^{\mathrm{rev}}}\mu,z)=\mathcal B(\mu,M_pz).
\end{equation}

\begin{lemma}\label{sp:reverse-contraction}
Let $\mu_b>0$, $H>0$, $|z_b|\le H$, and
$\mathcal B(M_{p^{\mathrm{rev}}}\mu,z)=0$.  Then
\[
 |(M_pz)_b|\le H\quad(b\in\A),
 \qquad |(M_pz)_b|<H\quad(b\hbox{ occurs in }p).
\]
In particular, if $p$ contains every letter, $M_{p^{\mathrm{rev}}}\mu=r\mu$,
and $M_pz=\zeta z$ with $z\ne0$ and $\zeta\ne r$, then $|\zeta|<1$.
\end{lemma}

\begin{proof}
Induct on the length of $p$.  There is nothing to prove for the empty
word.  Write $p=cw$ and set $\mu'=C_c\mu$.  This vector is positive and
$M_{p^{\mathrm{rev}}}\mu=M_{w^{\mathrm{rev}}}\mu'$.  The induction hypothesis
bounds the coordinates of $y=M_wz$ by $H$, strictly at every coordinate
occurring in $w$.  Equation~\eqref{sp:pairing-reversal} also gives
$\mathcal B(\mu',y)=0$.  Multiplication by $C_c$ leaves all coordinates
except $c$ unchanged and replaces coordinate $c$ by $\sum_b y_b$.
Lemma~\ref{sp:strict-row} makes that coordinate strictly smaller than
$H$ in modulus.  This proves the first assertion.

For the eigenvalue assertion, \eqref{sp:pairing-reversal} gives
\[
 r\mathcal B(\mu,z)=\zeta\mathcal B(\mu,z).
\]
Thus $\mathcal B(\mu,z)=0$, and hence also
$\mathcal B(M_{p^{\mathrm{rev}}}\mu,z)=0$.  Take
$H=\max_b|z_b|>0$ and a coordinate attaining this maximum.  The strict
inequality at that coordinate is $|\zeta|H<H$.
\end{proof}

\begin{proposition}\label{sp:strict-pisot}
The matrix $M$ has a simple real eigenvalue $\lambda>1$ and every other
complex eigenvalue $\zeta$ satisfies $|\zeta|<1$.
\end{proposition}

\begin{proof}
Since $M$ is positive and integral, every row sum is at least $q\ge2$.
Perron--Frobenius theory gives a simple positive eigenvalue
$\lambda\ge q>1$ and a positive eigenvector.  The reversed directive also
contains every letter, so $M_{p^{\mathrm{rev}}}$ has a positive eigenvector
$\mu$ with positive eigenvalue $r$.

If $r\ne\lambda$, apply the last assertion of
Lemma~\ref{sp:reverse-contraction} to a Perron eigenvector of $M$.  It
would give $\lambda<1$, a contradiction.  Hence $r=\lambda$.  Every
other complex eigenvalue has a nonzero complex eigenvector, to which the
same assertion applies.
\end{proof}

\begin{lemma}\label{sp:irreducibility}
Let $P\in\Z[X]$ be monic with $P(0)\ne0$.  Suppose that $P$ has a simple
complex root $\lambda$, and that every root other than $\lambda$ has
modulus less than one.  Then $P$ is irreducible over $\Q$.
\end{lemma}

\begin{proof}
Every nonconstant monic rational divisor $Q$ of $P$ has a root $\alpha$.
It is a nonzero algebraic integer, since $P$ is monic and $P(0)\ne0$.
At least one conjugate $\gamma$ of $\alpha$ has modulus at least one:
otherwise the nonzero integral norm of $\alpha$ would have modulus less
than one.  The minimal polynomial of $\alpha$ divides $Q$, so $\gamma$
is a root of both $Q$ and $P$.  The root hypothesis forces
$\gamma=\lambda$.  Thus every nonconstant monic rational divisor of $P$
vanishes at $\lambda$.  A factorization into two such divisors would
make $\lambda$ a root of multiplicity at least two, a contradiction.
\end{proof}

\begin{corollary}\label{sp:irreducible-pisot}
The characteristic polynomial of $M$ is irreducible over $\Q$, and
$\lambda$ is a Pisot unit of degree $q$.  Thus $\varphi$ is a primitive
irreducible Pisot substitution.
\end{corollary}

\begin{proof}
The characteristic polynomial is monic, its constant coefficient is
$(-1)^q\det M\ne0$, and Proposition~\ref{sp:strict-pisot} supplies the
remaining hypotheses of Lemma~\ref{sp:irreducibility}.  Its other roots
are precisely the other conjugates of $\lambda$.  The constant
coefficient is a unit because $\det M=1$.
\end{proof}

\subsection{The actual displacement between two tiles of type \texorpdfstring{$a$}{a}}

Choose a positive left Perron vector $\ell$:
\begin{equation}\label{sp:perron-roof}
 \ell_b>0\quad(b\in\A),\qquad \ell M=\lambda\ell.
\end{equation}
A letter $b$ is represented by a tile of length $\ell_b$.  If
$x_0=0$ and $x_j=\sum_{i<j}\ell_{u_i}$, the one-sided word gives the
labelled tiles $[x_j,x_{j+1}]$.  Substitution expands their physical
lengths by $\lambda$.

\begin{lemma}\label{sp:aa-return}
Put $k=|\varphi(a)|-1$.  Then $u_ku_{k+1}=aa$, these are consecutive
occurrences of the one-letter word $a$, and
\[
 x_{k+1}-x_k=\ell_a>0.
\]
Consequently $\ell_a$ is a real return displacement between tiles of
the same type in the substitution tiling system.
\end{lemma}

\begin{proof}
Write $\varphi(a)=aV$.  Lemma~\ref{sp:word-matrix} gives $V\ne\varnothing$
and says that $\varphi(a)$ ends with $a$.  The next block in
\[
 \varphi^2(a)=\varphi(a)\varphi(V)
\]
begins with $a$.  This is the asserted occurrence at positions $k,k+1$.
There is no integer position strictly between them, and the difference
of their left endpoints is exactly $\ell_{u_k}=\ell_a$.

For the two-sided tiling interpretation, uniform recurrence gives
occurrences of this same factor arbitrarily far from the beginning of
$u$.  A limit of centred finite windows gives a legal two-sided word
containing it.  Its Perron-length tiling contains the two tiles just
described, so the displacement is a genuine return in the real tiling
hull.
\end{proof}

\section{Positioned overlaps and a finite system for the prefix \texorpdfstring{$a$}{a}}
\label{sec:specified-pairs}

This section supplies the finite balanced-pair system that will make
the later disagreements sparse.  The construction retains the prefix
$a$ throughout.  It uses real tile lengths \eqref{sp:perron-roof} and
coincidences of actual positioned descendants.

For precision about the spectral input, the pinned Liu--Liu theorem
concerns the translation flow on the Perron-length suspension of the
two-sided substitution system~\cite{LiuLiu}.
Corollary~\ref{sp:irreducible-pisot} verifies its irreducible Pisot
hypothesis, and \eqref{sp:perron-roof} is precisely its positive left
Perron roof hypothesis.  After relabelling the finite alphabet if
necessary, the theorem therefore gives pure discrete spectrum for
the real translation flow of the present $\varphi$-tiling system.
Its pure discrete spectrum
statement is density, in complex $L^2$ for the unique invariant
probability measure, of the span of simultaneous eigenfunctions for
all real translations.  An eigenfunction satisfies the $L^2$ identity
$f\circ T_s=e^{2\pi i\xi s}f$ for every $s\in\R$, for some real $\xi$.
The proof below uses quantitative geometric and
inflation-history results in that same pinned development.  We state
the required chain estimates explicitly and explain their extraction.
Sirvent--Solomyak~\cite[Theorems~4.1(a) and~5.6]{SS} provide the classical
spectral and balanced-pair context; the argument here constructs the
specified-prefix system from positioned overlaps.  In particular, no
identification of the symbolic shift spectrum with the real-flow
spectrum enters the argument.

\subsection{Finite population chains and the geometric input}

For the moment, retain $q=|\A|\ge2$ and let $\sigma$ be any primitive
substitution on $\A$ whose
column incidence $N$ has irreducible characteristic polynomial, a simple
Perron eigenvalue $\lambda>1$, and all other eigenvalues of modulus less
than one.  Fix a positive left eigenvector $\ell N=\lambda\ell$ and put
$h(v)=\ell v$ for $v\in\Z^{\A}$.
The coordinates of $\ell$ are linearly independent over $\Q$.
Indeed, if $\ell v=0$ for a nonzero rational vector $v$, then $\ell$
vanishes on the $N$-invariant cyclic span of $v$.  Irreducibility of
the characteristic polynomial makes that span all of $\Q^{\A}$,
contradicting $\ell>0$.  In particular, $h$ is injective on the
population lattice.

A positioned letter is a pair $(v,b)\in\Z^{\A}\times\A$.  It represents
an oriented edge from $v$ to $v+e_b$, and its physical tile is the interval
$[h(v),h(v)+\ell_b]$.  A finite population chain is a finitely supported
rational linear combination of these edges.  Write $[v,b]$ for an edge,
$\delta_v$ for a vertex, and define
\[
 \partial[v,b]=\delta_{v+e_b}-\delta_v,\qquad
 \|C\|_1=\sum_{v,b}|C(v,b)|.
\]
A chain is closed if $\partial C=0$.  For a word $W$, set
\[
 [v,W]=\sum_{j<|W|}[v+\Par(W[0,j)),W_j].
\]
It has boundary $\delta_{v+\Par(W)}-\delta_v$.  Edge substitution is
the rational linear map
\[
 E[v,b]=[Nv,\sigma(b)].
\]
Then
\begin{equation}\label{sp:chain-substitution}
 E^n[v,W]=[N^nv,\sigma^n(W)].
\end{equation}
Let $\operatorname{Occ}(v,W)$ denote the finite list of positioned
letters in the displayed expression for $[v,W]$.

\begin{proposition}[Native geometric cycle estimates]\label{sp:cycle-input}
Under the preceding hypotheses, the following assertions hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $C\ne0$ and $D$ are closed finite population chains, there is
      $K>0$ such that
      \[
       \|E^nD\|_1\le K\|E^nC\|_1\qquad(n\ge0).
      \]
\item There is a closed finite population chain $C\ne0$ such that
      \[
       \lambda^{-n}\|E^nC\|_1\longrightarrow0.
      \]
\end{enumerate}
These assertions use the actual substitution, its Perron roof, and
finite chains in $\Z^{\A}$.
\end{proposition}

\begin{proof}
We describe the precise pinned inputs and the passage from them to the
two estimates; this also specifies the carrier of the real action.
The algebraic comparison result in the Liu--Liu development states
that, for a nonzero closed chain, its first $q-1$ substituted chains are
linearly independent over the fraction field of the Laurent algebra
$\Q[\Z^{\A}]$.  They span the closed-chain space over that field.
The finite-span comparison estimate for the contracting strip gives
exactly the constant $K$ in (a), uniformly over $n$~\cite{LiuLiu}.
Here both closed chains are arbitrary finite rational chains; there is
no assumption of a coincidence or of a growth bound on either chain.

For (b), the following are the geometric ingredients proved in the
pinned development~\cite{LiuLiu}.  Let $\Omega_\sigma$ be the actual
Perron-length tiling suspension and $F$ its inflation.  Its compact
inflation-history space is
\[
 X=\{(T_0,T_1,\ldots): F(T_{j+1})=T_j\},
 \qquad \pi(T_0,T_1,\ldots)=T_0.
\]
The real flow on $X$ translates level $j$ by $s/\lambda^j$; hence $\pi$
intertwines it with translation by $s$ on $\Omega_\sigma$.  The pinned
construction supplies a continuous surjection $p:X\to G$ onto a
compact metrizable abelian group, with a dense real rotation on $G$.
Inflation on $X$ is bijective and descends to an injective map on $G$.
There is an integer $c>0$ such that Haar almost every fibre of $p$ has
exactly $c$ elements.  These regular fibres are dense, and their
distinct projected rows have no common labelled tile.  Histories with
the same phase project to rows on a common population grid.

Consider the closure of the ordered enumerations of these regular
$c$-element fibres.  Its elements are called complete packets; their
projected rows are actual tilings.  The pinned packet-discrepancy
result gives two complete packets of the same phase whose projected
labelled-tile multiplicities differ at some real endpoint.  This
result requires $c>0$, including $c=1$.  On the compact space $Y$ of
same-phase pairs of complete packets there are continuous observations
$L,R:Y\to\Omega_\sigma^c$, equivariant for real translation, and points
$y_n$ whose observed rows are precisely the $n$th inflations of the
chosen pair.

The regular-fibre and finite-offset results further give a closed set
$B\subset Y$ with the following two properties.  Every invariant
probability measure gives $B$ measure zero.  If, for some type $b$, the
two observed packets have different multiplicities of a tile starting
at $s\in[-\ell_b,0]$, then the observation point lies in $B$.  Thus $B$
detects a discrepancy of a labelled tile covering the origin, and
detects it throughout that tile's physical interval.  The nullity
assertion follows from the fact that, for every invariant probability
measure on $Y$, the two projected packets agree up to permutation
almost everywhere.  These statements concern the literal projected
tiles, including their endpoints and labels.

For completeness, here is the chain extraction from these facts.
The closed, universally null set $B$ satisfies
\begin{equation}\label{sp:uniform-null}
 \sup_{y\in Y}\frac1T\int_0^T\mathbf1_B(S_sy)\,ds\longrightarrow0
 \quad(T\longrightarrow\infty).
\end{equation}
Indeed, a contrary sequence of orbit averages has a weak limit which
is invariant; the upper bound for the mass of a closed set under weak
convergence contradicts its zero mass.  The same argument applies in
negative time.  Choose two times, one on each side of the observed
discrepancy, for which the translated pair is outside $B$, and avoid
the countable set of tile endpoints.  At either cut the crossing-tile
multiplicities of the packets agree.  On their common population grid,
cut out the intervening finite word segments.  The difference $C$ of
their word chains has equal multisets of starting and ending vertices,
so $\partial C=0$.  The original multiplicity discrepancy is a
nonzero coefficient of $C$.

The equality at the two cuts also identifies every coefficient
remaining after cancellation in $E^nC$ with an actual multiplicity
discrepancy of the inflated packets between the inflated cuts.  This
is the cut-and-inflate identity for the native word chains in the
pinned development.  Choose an anchor on the common population grid
and a constant $L_0>0$ enclosing these intervals and one additional
tile length.  All physical tile intervals associated with nonzero
coefficients of $E^nC$ lie inside one window of length $L_0\lambda^n$.
On each such tile interval, the corresponding translated observation
point belongs to $B$.  If $\ell_{\min}=\min_b\ell_b$ and $J$ exceeds the total number of
cut segments in the two packets, integration of their tile
multiplicities gives
\[
 \ell_{\min}\|E^nC\|_1
 \le J\int_0^{L_0\lambda^n}\mathbf1_B(S_sy'_n)\,ds
\]
for suitable translates $y'_n$ of $y_n$.  At a point which is not an
endpoint, each cut segment contributes at most one covering tile;
this proves the stated domination, with cancellation only decreasing
the multiplicity.  Equation~\eqref{sp:uniform-null} proves (b).

This extraction is the geometric part of the local positioned-overlap
argument recorded in the frozen proof sources~\cite{Frozen}.  It uses
the pinned comparison, phase, regular-packet, and cut-word theorems
just specified; it does not assume a universal equivalence between
pure discrete spectrum and termination of every balanced-pair
algorithm.
\end{proof}

\begin{proposition}\label{sp:overlap}
Let $i,j\in\A$ and $z\in\Z^{\A}$.  Suppose that the intervals
$[0,\ell_i]$ and $[h(z),h(z)+\ell_j]$ have an intersection of positive
length.  Then for some $n\ge0$ the two lists
\[
 \operatorname{Occ}(0,\sigma^n(i)),\qquad
 \operatorname{Occ}(N^nz,\sigma^n(j))
\]
contain a common positioned letter.
\end{proposition}

\begin{proof}
Choose $s<t$ such that $[s,t]$ is contained in both parent intervals.
Suppose that the two occurrence lists have no common member at any
level.  Choose words $U,V$ with $\Par(V)-\Par(U)=z$, using the positive
and negative parts of $z$.  Choose further words $R,S$ so that
$\Par(UiR)=\Par(VjS)$.  With $v=-\Par(U)$, the chain
\[
 D=[v,UiR]-[v,VjS]
\]
is closed, and its two marked parent letters $i,j$ start at population
positions $0,z$ respectively.

Put $H_0=1+\sum_b\ell_b$.  At level $n$, the two marked patches cover
$[\lambda^ns,\lambda^nt]$.  Every upper tile meeting its interior has
a nonzero coefficient in $E^nD$: cancellation with a lower tile in
the marked patch is excluded by hypothesis, while the lower prefix
and suffix lie outside the interior of that parent's interval.
Tiles within either word have disjoint interiors.  Integrating this
cover, and using that each tile length is at most $H_0$, gives
\[
 \lambda^n(t-s)\le H_0\|E^nD\|_1.
\]
In particular $D\ne0$.  Apply Proposition~\ref{sp:cycle-input}(a) with
the nonzero slow chain supplied by part (b).  It implies
$\lambda^{-n}\|E^nD\|_1\to0$, contradicting the last inequality.
\end{proof}

\subsection{Finite offsets and bounded irreducible factors}

\begin{lemma}\label{sp:finite-offsets}
Fix words $V,W$ and $R_0\ge0$.  There are only finitely many vectors
\[
 z=\Par(Q)-\Par(P)
\]
for which, at some common level $n$, $P$ is a proper prefix of
$\sigma^n(V)$, $Q$ is a proper prefix of $\sigma^n(W)$, and
$|h(z)|\le R_0$.  The two words $V,W$ need not be legal substitution
words.
\end{lemma}

\begin{proof}
Let $f>0$ be a right Perron vector of $N$.  If a real row vector $r$
satisfies $rf=0$, the row action $r\mapsto rN$ on this invariant
hyperplane has all its eigenvalues of modulus less than one.  Jordan
normal form therefore gives
\[
 \sum_{m\ge0}|rN^md|<\infty
 \quad\hbox{for each fixed }d\in\R^{\A}.
\]
Equivalently, one may use the summable stable-row estimate in the
pinned development.  This assertion permits nontrivial Jordan blocks.

Let $\mathcal D_V$ consist of the populations of all proper prefixes
of the words $\sigma(b)$, together with the populations of all prefixes
of $V$.  Repeatedly locate a prefix inside the image of its last
parent letter.  Induction gives, for each proper prefix $P$ of
$\sigma^n(V)$, a digit expansion
\[
 \Par(P)=\sum_{m=0}^n N^md_m,\qquad d_m\in\mathcal D_V.
\]
The prefixes of $V$ account for the final digit; they cannot be
omitted for arbitrary seed words.  Since $\mathcal D_V$ is finite,
the preceding summability gives a bound for $|r\Par(P)|$ independent
of $n$ and $P$.  The same argument applies to $W$ and $Q$.

For each coordinate $b$, take
\[
 r_b=e_b^{\mathsf T}-\frac{f_b}{\ell f}\ell.
\]
Then $r_bf=0$ and
\[
 z_b=r_bz+\frac{f_b}{\ell f}h(z).
\]
Both terms on the right are bounded independently of the level.
Thus all coordinates of the integral vector $z$ lie in fixed bounded
intervals.  There are only finitely many such vectors.
\end{proof}

A balanced pair is a pair $(V,W)$ of nonempty finite words with
$\Par(V)=\Par(W)$.  Its two words have the same length.  It is
irreducible if it has no proper nonempty balanced prefix.  Cutting at
all positions where the two prefix populations agree gives its
unique decomposition $\Irr(V,W)$ into irreducible balanced pairs.
A coincidence is a pair $(b,b)$ of single letters.  Define
\[
 \Theta(V,W)=\Irr(\sigma(V),\sigma(W))
\]
and extend $\Theta$ by concatenation to lists of pairs.  Nonerasing
ensures that each such list is nonempty.  Uniqueness of the cuts gives
\begin{equation}\label{sp:decomposition-iterate}
 \Irr(\sigma^n(V),\sigma^n(W))=\Theta^n\Irr(V,W).
\end{equation}
Indeed every original balanced cut remains balanced after
substitution, and the additional cuts are precisely those made
inside its consecutive components.

\begin{proposition}\label{sp:bounded-pairs}
For every balanced pair $(V,W)$ there is an integer $B_{V,W}$ such that
every component of $\Irr(\sigma^n(V),\sigma^n(W))$ has length at most
$B_{V,W}$ for every $n\ge0$.  At some level this decomposition contains
a coincidence.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{sp:finite-offsets} to $V,W$ with
$R_0=\sum_b\ell_b$.  If two parent tiles at a common level have
overlapping interiors, the difference of their prefix populations
has physical height of absolute value at most $R_0$.  Thus all
possible overlapping parent types $(i,j,z)$ belong to one finite
set.  Proposition~\ref{sp:overlap} supplies a matching positioned
descendant for each of them.  A match persists at every greater
depth: substitute the common letter and choose any of its children.
Take the maximum of these finitely many depths, denoted by $m$.

This same $m$ works for every parent at every level.  To see this,
consider any upper parent in $\sigma^k(V)$.  Its left endpoint is
strictly before the end of the word.  The lower word $\sigma^k(W)$
has the same total population and hence the same physical length.
Choose the lower tile covering that endpoint, with a strictly larger
right endpoint.  The two parent interiors overlap in a positive
interval, so their $m$th images have a common positioned letter.
Adding the two global parent-prefix populations to the descendant
positions shows that the resulting global prefixes have equal
populations.  They therefore have equal ordinary word lengths as
well.  We have obtained an actual balanced cut, followed by the same
letter in both words, inside the image of each upper parent.

Put $B=\max_b|\sigma^m(b)|\ge1$.  At a level $m+k$, suppose an
irreducible component begins at position $L$ and has length greater
than $2B$.  In the decomposition into $m$th images of the letters of
$\sigma^k(V)$, choose the first parent image starting at or after
$L+1$.  Its start $s$ satisfies
\[
 L+1\le s\le L+1+B.
\]
Such a parent exists because the component extends beyond
$L+1+B$.  The matching-letter cut supplied above has position $c$
with $s\le c<s+B$.  Since all indices are integers,
\[
 L<c\le L+2B<L+|\text{component}|.
\]
The prefixes preceding the component are balanced, and so is the
global prefix ending at $c$.  Their difference is a proper nonempty
balanced prefix of the component, contrary to irreducibility.
Thus $2B$ bounds all component lengths at levels at least $m$.
Taking the maximum with $|\sigma^j(V)|$ for $0\le j<m$ gives
$B_{V,W}$.

Finally use the matching descendant inside the first upper parent
at level zero.  In $\sigma^m(V),\sigma^m(W)$ the two prefixes before
that common letter have equal populations.  Both the cut before the
letter and the cut after it are balanced.  The canonical decomposition
therefore contains the singleton pair of that letter.  This proves
the coincidence assertion, including the case $m=0$.
\end{proof}

\subsection{Termination at the prescribed prefix}

Let $v$ be a one-sided fixed point of $\sigma$, and let $x$ be a
nonempty prefix of $v$.  If $i<j$ are consecutive starting positions
of $x$, the corresponding actual return pair is
\begin{equation}\label{sp:return-pair}
 \bigl(v[i,j),\ v[i+|x|,j+|x|)\bigr).
\end{equation}
The word identity $v[i,j)x=xv[i+|x|,j+|x|)$ shows that it is balanced.
This identity also holds when the occurrences of $x$ overlap.

\begin{theorem}\label{sp:prefix-termination}
For every nonempty prefix $x$ of a one-sided fixed point $v$ of a
primitive irreducible Pisot substitution, there is a finite set
$\Gamma$ of irreducible balanced pairs with the following properties:
the decomposition of every actual return pair \eqref{sp:return-pair}
uses only $\Gamma$; $\Theta$ maps $\Gamma$ into $\Gamma^+$; and every
member of $\Gamma$ produces a coincidence after finitely many
iterations of $\Theta$.
\end{theorem}

\begin{proof}
Primitivity implies uniform recurrence of $v$, by the same
bounded-image argument as in Lemma~\ref{sp:word-matrix}.  Hence there is
$R$ such that an occurrence of $x$ starts between $s$ and $s+R$ for
every $s\ge0$.  For consecutive occurrences at $i<j$, use $s=i+1$.
Consecutivity implies $j\le i+1+R$.  Both words in
\eqref{sp:return-pair} therefore have length at most $R+1$, and there
are only finitely many initial return pairs.

Let $\Gamma$ be the union, over these initial return pairs and all
levels $n\ge0$, of the components of their substituted
decompositions.  Proposition~\ref{sp:bounded-pairs} bounds component
lengths separately for each of the finitely many seeds.  Over a
finite alphabet their union is finite.  Identity
\eqref{sp:decomposition-iterate} proves closure under $\Theta$, and
level zero gives coverage of every actual return pair.  Apply the
coincidence assertion of Proposition~\ref{sp:bounded-pairs} to each
member of $\Gamma$, and use
\eqref{sp:decomposition-iterate} once more.
\end{proof}

\begin{theorem}[The specified-prefix system]\label{sp:specified}
For the word $u$ and substitution $\varphi$ of
Theorem~\ref{thm:main}, there is a finite set $\Gamma$ of irreducible
balanced pairs such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The irreducible decomposition of every return pair between
      consecutive occurrences of the single letter $a$ in $u$ uses
      only members of $\Gamma$.
\item The lift $\Theta\gamma=\Irr(\varphi(V),\varphi(W))$, for
      $\gamma=(V,W)\in\Gamma$, is a nonempty word over $\Gamma$.
\item Every word $\Theta\gamma$ begins with the coincidence $(a,a)$.
\item If $\gamma$ is a coincidence, every component of
      $\Theta\gamma$ is a coincidence.
\end{enumerate}
Thus the balanced-pair algorithm terminates with coincidence for
the prefix $a$ itself.  No primitivity assertion about $\Theta$ is
required.
\end{theorem}

\begin{proof}
Corollary~\ref{sp:irreducible-pisot} and
Lemma~\ref{sp:word-matrix} verify the substitution and fixed-point
hypotheses of Theorem~\ref{sp:prefix-termination}; the word $a$ is
the initial letter of $u$.  This gives (i) and (ii).  Both words of
every substituted nonempty pair begin with $a$, so their first
balanced cut is at position one.  This proves (iii).  For a
coincidence $(b,b)$ the substituted words are identical, and cutting
at every letter gives (iv).  Lemma~\ref{sp:aa-return} has already
identified the associated single-letter Perron displacement as an
actual real return, at a specified position of $u$.
\end{proof}

\section{Finite-word noncancellation and actual sparse discrepancies}
\label{sec:combinatorics}

Throughout this section, $a=a_1$ is the first letter of the covering
directive, $\varphi=L_{a_1}\circ\cdots\circ L_{a_r}$, and $u$ is its
specified prefix limit. Put
\[
 \psi=L_{a_2}\circ\cdots\circ L_{a_r},\qquad
 W_h(b)=\varphi^h(b)\quad(b\in\A,\ h\in\N).
\]
An empty product is the identity. We extend $W_h$ to words by
concatenation, so that $W_h(V)=\varphi^h(V)$. All indices start at zero.
The elementary properties established above give $u=\varphi(u)$:
every image $\varphi(b)$ begins with $a$, ends with $b$, and contains
every letter. In particular, the words $W_h(a)$ are nested prefixes of
$u$ and their lengths tend to infinity.

Fix a nonconstant map $d:\A\to\Z$ and a complex number $\beta$ with
$|\beta|>1$, and set $t=\beta^{-1}$. Thus $0<|t|<1$. Algebraicity of
$\beta$ will enter only in the next section. We shall combine two
facts: loss into coincidences makes the actual discrepancies sparse,
and a finite-word invariant ensures that some discrepancies still
have nonzero evaluation at this fixed $t$.

\subsection{A finite-word evaluation that cannot become constant}

For a finite word $V$ define
\begin{equation}\label{co:eval-def}
 P_t(V)=\sum_{i=0}^{|V|-1}d(V_i)t^i,\qquad
 Z_t(V)=\frac{P_t(V)}{1-t^{|V|}}\quad(V\ne\varnothing).
\end{equation}
Every denominator in this definition is nonzero, since
$|t^{|V|}|<1$. Concatenation gives
\begin{equation}\label{co:concat}
 P_t(XY)=P_t(X)+t^{|X|}P_t(Y).
\end{equation}

\begin{lemma}[Right composition]\label{co:multiplier}
Let $(V_i)_{i\in\A}$ be nonempty letter images of a morphism.
Right composition by $L_c$ changes them to $V'_c=V_c$ and
$V'_i=V_cV_i$ for $i\ne c$. Then
\begin{equation}\label{co:multiplier-eq}
 Z_t(V'_i)-Z_t(V'_c)
 =\frac{t^{|V_c|}(1-t^{|V_i|})}{1-t^{|V_c|+|V_i|}}
       \bigl(Z_t(V_i)-Z_t(V_c)\bigr)\quad(i\ne c).
\end{equation}
The multiplier is nonzero. Consequently a nonconstant family of
$Z_t$-values remains nonconstant after right composition by $L_c$.
\end{lemma}
\begin{proof}
Write $m=|V_c|$, $q=|V_i|$, $p=P_t(V_c)$, and $z=P_t(V_i)$.
Using~\eqref{co:concat}, the difference on the left is
\[
 \frac{p+t^m z}{1-t^{m+q}}-\frac{p}{1-t^m}
 =\frac{t^m\bigl((1-t^m)z-(1-t^q)p\bigr)}
        {(1-t^{m+q})(1-t^m)},
\]
which is~\eqref{co:multiplier-eq}. The factors $t^m$, $1-t^q$, and
$1-t^{m+q}$ are all nonzero. If all new values were equal, they would
equal $Z_t(V'_c)=Z_t(V_c)$, and the identity would force every old
value to equal $Z_t(V_c)$ as well.
\end{proof}

For any two finite words put
\begin{equation}\label{co:Q-def}
 Q_h(U,V)=P_t(W_h(U))-P_t(W_h(V)).
\end{equation}

\begin{corollary}[A surviving anchored seed at every depth]
\label{co:seed-nonzero}
For every $h\ge0$, the family $(Z_t(W_h(b)))_{b\in\A}$ is
nonconstant. In particular, for the fixed first letter $a$ there exists
$b\ne a$ such that
\[
 Q_h(ab,ba)\ne0.
\]
The letter $b$ may depend on $h$ and on $t$.
\end{corollary}
\begin{proof}
Initially the values are $Z_t(b)=d(b)/(1-t)$, a nonconstant family.
Append the directive letters successively on the right of the current
morphism. This constructs $L_{a_1}\circ\cdots\circ L_{a_r}$ in the
prescribed order, and repeating the directive $h$ times constructs
$\varphi^h$. Lemma~\ref{co:multiplier} applies at every step.
Thus some $b\ne a$ satisfies $Z_t(W_h(a))\ne Z_t(W_h(b))$.
For nonempty words $X,Y$, direct use of~\eqref{co:concat} gives
\begin{equation}\label{co:commutator}
 P_t(XY)-P_t(YX)
 =(1-t^{|X|})(1-t^{|Y|})\bigl(Z_t(X)-Z_t(Y)\bigr).
\end{equation}
Apply this identity to $X=W_h(a)$ and $Y=W_h(b)$. Its two leading
factors are nonzero.
\end{proof}

\begin{remark}[Individual cancellations do occur]\label{co:cancellation}
Take the period $0123$, put $\beta=1+i$, and use the coding
\[
 (d(0),d(1),d(2),d(3))=(-4,-4,0,13).
\]
Exact evaluation at $t=(1-i)/2$ gives
\[
 Q_1(01,10)=Q_1(02,20)=0,\qquad
 Q_1(03,30)=-\frac1{16}-\frac{127}{2048}i\ne0.
\]
These are finite polynomial evaluations, for the same composition
convention as above. They show why the proof selects a surviving seed
instead of prespecifying one. This calculation is illustrative; the
infinite-word assertions below follow from the general arguments.
\end{remark}

\subsection{Actual return seeds and their infinite pair stream}

Recall that a balanced pair $(U,V)$ consists of nonempty words with
the same letter counts. It is irreducible if no nonempty proper pair
of prefixes has the same letter counts. Cutting at successive first
balanced positions gives its unique irreducible decomposition.
A one-letter pair $(b,b)$ is a \emph{coincidence}; every other
irreducible pair is a \emph{mismatch}. Write
\[
 \sigma_a=(a,a),\qquad \sigma_b=(ab,ba)\quad(b\ne a),
 \qquad \iota(b)=\sigma_b,
\]
and extend $\iota$ to words by concatenation of pairs.

\begin{lemma}[Every seed is an actual return pair]\label{co:actual-seeds}
Every $\sigma_b$ is an irreducible pair obtained from two consecutive
occurrences of the prefix $a$ in $u$. Consequently the finite closed
family $\Gamma$ furnished by Theorem~\ref{sp:specified} contains
all the $\sigma_b$.
\end{lemma}
\begin{proof}
Let $v=\psi(u)$, so that $u=L_a(v)$. The word $u$ contains every
letter, since its prefix $\varphi(a)$ does, and each elementary
morphism preserves letters already present. Thus $v$ contains every
letter as well. Choose $k$ with $v_k=b$, and put
\[
 q=|L_a(v_0v_1\cdots v_{k-1})|.
\]
If $b=a$, the block $L_a(b)=a$ and the initial letter $a$ of the
next block give $u_qu_{q+1}=aa$. The return pair is $(a,a)$.
If $b\ne a$, the block $L_a(b)=ab$ followed by that same initial
letter of the next block gives $u_qu_{q+1}u_{q+2}=aba$.
There is no $a$ strictly between the positions $q$ and $q+2$, so
these are consecutive occurrences. The top word from $q$ to $q+2$
exclusive is $ab$, and the word of the same length starting at
$q+1$ is $ba$. Hence the return pair is exactly $(ab,ba)$.
It is irreducible because its length-one prefixes have different
letter counts. The coincidence is irreducible as well. The specified
return theorem covers the irreducible factors of every actual return
pair for this prefix, giving the asserted membership in $\Gamma$.
\end{proof}

For $\gamma=(U,V)\in\Gamma$, let
\[
 \Theta(\gamma)=\Irr(\varphi(U),\varphi(V)).
\]
The family $\Gamma$ is closed under this operation. The map $\Theta$
is a nonerasing morphism on pair words: its two concatenated rows are
$\varphi(U)$ and $\varphi(V)$. Every $\Theta(\gamma)$ starts with
$(a,a)$, because both row images start with $a$ and the canonical
first cut is then after one letter. A coincidence produces only
coincidences. These properties do not require $\Theta$ to be primitive.

For a finite pair word $q$, let $|q|_\Gamma$ denote the number of
pair symbols, and let $\pi_1q,\pi_2q$ denote its concatenated rows.
For $N\ge0$ define the morphism from letter words to pair words
\begin{equation}\label{co:pack-def}
 F_N(V)=\Theta^N\bigl(\iota(\psi(V))\bigr),\qquad
 w^{(N)}=F_N(u).
\end{equation}
Every letter image under $F_N$ is nonempty, so the infinite
concatenation is well defined. All its pair symbols belong to $\Gamma$.

\begin{lemma}[Rows and recurrent actual descendants]\label{co:rows-recurrence}
For every finite word $V$,
\begin{equation}\label{co:pack-top}
 \pi_1F_N(V)=W_{N+1}(V).
\end{equation}
For every $h\ge0$, the two infinite expanded rows satisfy
\begin{equation}\label{co:rows}
 W_h(\pi_1w^{(N)})=u,
 \qquad
 u=W_{h+N}(a)\,W_h(\pi_2w^{(N)}).
\end{equation}
Moreover, if $b\ne a$ and a type $\gamma$ occurs in
$\Theta^N(\sigma_b)$, then $\gamma$ occurs at arbitrarily large
pair positions in the actual stream $w^{(N)}$.
\end{lemma}
\begin{proof}
The top row of $\iota(\psi(V))$ is $L_a(\psi(V))=\varphi(V)$.
The row projections commute with the lift, proving~\eqref{co:pack-top}.
For each letter, $\pi_1\sigma_b\,a=a\,\pi_2\sigma_b$.
Concatenation therefore gives
\[
 \pi_1\iota(V)\,a=a\,\pi_2\iota(V)
\]
for every finite word $V$. Applied to successively longer prefixes
of $v=\psi(u)$, this identity says that the bottom row of $w^{(0)}$
is $u$ with its initial $a$ removed. Equivalently,
$u=a\,\pi_2w^{(0)}$, while $\pi_1w^{(0)}=u$.
Apply $W_{h+N}$ and use $W_{h+N}(u)=u$ and the row identities for
$\Theta^N$. This proves~\eqref{co:rows}. In particular these are
identities of actual concatenated words, not assertions about abstract
pair types alone.

For the last assertion, $b\ne a$ belongs to the directive tail.
Every nonempty image under $\psi$ contains $b$: the step $L_b$
inserts it, and subsequent steps preserve it. Hence, for every
$c\in\A$, the pair word $\iota(\psi(c))$ contains $\sigma_b$,
and $F_N(c)$ contains the whole word $\Theta^N(\sigma_b)$.
It thus contains $\gamma$. The actual stream is the concatenation
of the nonempty blocks $F_N(u_0),F_N(u_1),\ldots$. Their starting
pair positions tend to infinity, and each supplies an occurrence of
$\gamma$. No recurrence of an inaccessible member of $\Gamma$ is
being inferred.
\end{proof}

\subsection{Absorption measured by future symbolic lengths}

We use one uniform comparison of letter-image lengths. There is an
integer $C\ge1$ such that
\begin{equation}\label{co:ratio}
 |W_h(b)|\le C|W_h(c)|
 \quad(h\ge0,\ b,c\in\A).
\end{equation}
For completeness, one may take $C=\max_{b\in\A}|\varphi(b)|$.
At level zero all lengths equal one. At level $h\ge1$, choose a
letter whose $W_{h-1}$-image has maximum length. Every $\varphi(c)$
contains this letter, whereas $\varphi(b)$ has at most $C$ letters.
Expanding these two words by $W_{h-1}$ proves~\eqref{co:ratio}.
Consequently, for every finite word $V$,
\begin{equation}\label{co:word-ratio}
 |W_h(V)|\le C|V|\,|W_h(c)|\quad(c\in\A).
\end{equation}

For a finite pair word $q=\delta_0\cdots\delta_{k-1}$, with
$\delta_i=(U_i,V_i)\in\Gamma$, define
\begin{equation}\label{co:future-mass}
 E_h(q)=\sum_{i<k}|W_h(U_i)|=|W_h(\pi_1q)|,
 \qquad
 M_h(q)=\sum_{\substack{i<k\\\delta_i\text{ a mismatch}}}|W_h(U_i)|.
\end{equation}
Balancedness gives $|W_h(U_i)|=|W_h(V_i)|$. Both quantities are
additive under concatenation and monotone under taking prefixes;
in particular $0\le M_h(q)\le E_h(q)$. Multiplicities of pair
occurrences are retained in these sums. The projection identity gives
\begin{equation}\label{co:extent-lift}
 E_h(\Theta^Nq)=E_{h+N}(q).
\end{equation}

\begin{lemma}[Uniform loss at every future depth]\label{co:absorption}
There is a number $0<\theta<1$, depending on $\varphi$ and $\Gamma$
only, such that for all $h,N\ge0$ and all finite pair words $q$ over
$\Gamma$,
\begin{align}
 M_h(\Theta q)&\le\theta M_{h+1}(q),\label{co:one-step-loss}\\
 M_h(\Theta^Nq)&\le\theta^N E_{h+N}(q)
                 =\theta^N E_h(\Theta^Nq).\label{co:iterated-loss}
\end{align}
\end{lemma}
\begin{proof}
Set
\[
 \kappa=1+C\max_{(U,V)\in\Gamma}|\varphi(U)|,
 \qquad \theta=1-\kappa^{-1}.
\]
The family contains a seed, every row is nonempty, and $C\ge1$;
thus $\kappa>1$. If $\gamma=(U,V)$ is a mismatch, the initial
coincidence $(a,a)$ in $\Theta\gamma$ removes at least
$|W_h(a)|$ from the total length counted by $M_h$. Therefore
\[
 M_h(\Theta\gamma)
 \le |W_{h+1}(U)|-|W_h(a)|.
\]
On the other hand,~\eqref{co:word-ratio} applied to $\varphi(U)$ gives
\[
 |W_{h+1}(U)|\le C|\varphi(U)|\,|W_h(a)|
                  \le\kappa |W_h(a)|.
\]
Combining these inequalities proves
$M_h(\Theta\gamma)\le\theta |W_{h+1}(U)|$.
If $\gamma$ is a coincidence, both $M_h(\Theta\gamma)$ and its
contribution to $M_{h+1}(q)$ are zero. Sum over the pair occurrences
in $q$ to obtain~\eqref{co:one-step-loss}. Closure of $\Gamma$
allows this estimate to be iterated, with the future depth increased
at each step:
\[
 M_h(\Theta^Nq)\le\theta^N M_{h+N}(q)
                  \le\theta^N E_{h+N}(q).
\]
Equation~\eqref{co:extent-lift} completes the proof.
\end{proof}

For a stream $z$, write $z[0,k)$ for its prefix of length $k$.
The next estimate controls incomplete prefixes of the actual pair
stream with a threshold independent of the future expansion depth.

\begin{lemma}[A uniform prefix estimate]\label{co:prefix-density}
For fixed $N$, set $K_N=|F_N(u_0)|_\Gamma$. Then, for every $h\ge0$
and every $k\ge K_N$,
\begin{equation}\label{co:prefix-loss}
 M_h(w^{(N)}[0,k))
 \le(1+C)\theta^N E_h(w^{(N)}[0,k)).
\end{equation}
Consequently, given $\eta>0$, choose $N\ge0$ such that
\begin{equation}\label{co:choose-N}
 2(1+C)\theta^N\le\eta.
\end{equation}
For this one $N$ and its one threshold $K_N$, the inequality
\begin{equation}\label{co:density-ready}
 2M_h(w^{(N)}[0,k))\le\eta E_h(w^{(N)}[0,k))
\end{equation}
holds simultaneously for all $h\ge0$ and all $k\ge K_N$.
\end{lemma}
\begin{proof}
Let $r$ be the least integer for which
$|F_N(u[0,r))|_\Gamma>k$. Such an $r$ exists because each input
letter contributes a nonempty pair block. Since $k\ge K_N$, we have
$r\ge2$. The complete prefix $F_N(u[0,r-1))$ is contained in
$w^{(N)}[0,k)$, and the latter is contained in $F_N(u[0,r))$.
The first complete block $F_N(u_0)$ is contained in it as well.
By~\eqref{co:pack-top} and~\eqref{co:ratio}, the final block needed
to complete this prefix satisfies
\[
 \begin{split}
 E_h(F_N(u_{r-1}))
 &=|W_{h+N+1}(u_{r-1})|\\
 &\le C|W_{h+N+1}(u_0)|
  =C E_h(F_N(u_0))
 \le C E_h(w^{(N)}[0,k)).
 \end{split}
\]
It follows that
\begin{equation}\label{co:enclosure}
 E_h(F_N(u[0,r)))\le(1+C)E_h(w^{(N)}[0,k)).
\end{equation}
Apply~\eqref{co:iterated-loss} to the complete pair word
$F_N(u[0,r))=\Theta^N(\iota(\psi(u[0,r))))$, and use prefix
monotonicity of $M_h$ followed by~\eqref{co:enclosure}. This gives
\eqref{co:prefix-loss}. The choice in~\eqref{co:choose-N} is possible
because $\theta^N\to0$, and gives~\eqref{co:density-ready}.
Neither $N$ nor $K_N$ was chosen as a function of $h$ or $k$.
\end{proof}

\subsection{One actual type surviving on one infinite set of depths}

Fix $\eta>0$, choose $N$ as in~\eqref{co:choose-N}, and henceforth
write $w=w^{(N)}$. We abbreviate $Q_h(\gamma)=Q_h(U,V)$ for
$\gamma=(U,V)$.

\begin{lemma}[Actual simultaneous survivors]\label{co:survivors}
There are a mismatch type $\gamma_*$ occurring arbitrarily far out
in $w$ and an infinite set $\mathcal N\subseteq\N$ such that
\[
 Q_{n+1}(\gamma_*)\ne0\quad(n\in\mathcal N).
\]
In particular the mismatch positions of $w$ have an increasing
enumeration $f(0)<f(1)<\cdots$. There are fixed indices $j_0<j_1$
with
\[
 w_{f(j_0)}=w_{f(j_1)}=\gamma_*.
\]
\end{lemma}
\begin{proof}
For each $n\ge0$, Corollary~\ref{co:seed-nonzero} at depth
$n+1+N$ supplies $b\ne a$ with $Q_{n+1+N}(\sigma_b)\ne0$.
Write $\Theta^N(\sigma_b)=\delta_0\cdots\delta_{q-1}$.
The two rows of every $\delta_i$ have equal lengths after expansion
by $W_{n+1}$. Repeated concatenation therefore yields
\begin{equation}\label{co:factor-sum}
 Q_{n+1+N}(\sigma_b)
 =\sum_{i<q}t^{\,\sum_{v<i}|W_{n+1}(\pi_1\delta_v)|}
       Q_{n+1}(\delta_i).
\end{equation}
At least one summand has a nonzero $Q$-factor. The type in question
lies in the finite set
\[
 \Gamma_N^*=
 \bigcup_{b\ne a}\{\gamma:\gamma\text{ occurs in }
                                  \Theta^N(\sigma_b)\}\subseteq\Gamma.
\]
Every type in this set occurs arbitrarily far out in $w$ by
Lemma~\ref{co:rows-recurrence}. Since for each $n$ at least one
of these finitely many types has nonzero $Q_{n+1}$, some fixed
$\gamma_*$ has this property on an infinite set $\mathcal N$.
A coincidence has identical expanded rows and hence zero $Q_h$
at every depth, so $\gamma_*$ is a mismatch.

Its arbitrarily late actual occurrences ensure that the set of
mismatch positions is infinite. Enumerate that set increasingly as
$f(0),f(1),\ldots$, and choose two distinct occurrences of
$\gamma_*$. Their enumeration indices are fixed $j_0<j_1$.
The same condition $Q_{n+1}(\gamma_*)\ne0$ applies to both
occurrences for every $n\in\mathcal N$; no intersection of two
separately chosen infinite sets is taken.
\end{proof}

\subsection{Actual intervals, their density, and their scales}

For $n,k\ge0$ define
\begin{equation}\label{co:shift-boundary}
 s_n=|W_{n+1+N}(a)|,\qquad
 H_n(k)=E_{n+1}(w[0,k)).
\end{equation}
If $w_k=(U,V)$, the row identities~\eqref{co:rows} place
$W_{n+1}(U)$ at position $H_n(k)$ in $u$ and $W_{n+1}(V)$ at
position $H_n(k)+s_n$ in that same word. Balancedness identifies
the two block lengths and all preceding row lengths. Thus $s_n$
is the actual integer shift used in the comparison. The use of
$n+1$ as the future depth ensures a nonempty common initial word
even when $n=0$.

\begin{lemma}[Both endpoints are symbolic discrepancies]
\label{co:endpoints}
An irreducible mismatch $(U,V)$ has different last letters. For every
$n\ge0$, the words $W_{n+1}(U)$ and $W_{n+1}(V)$ differ at their
last position and have the common initial word $W_n(a)$.
If $p_n(U,V)$ is their first differing position, then
\begin{equation}\label{co:first-difference}
 |W_n(a)|\le p_n(U,V)<|W_{n+1}(U)|.
\end{equation}
\end{lemma}
\begin{proof}
An irreducible balanced pair of length one is a coincidence, so a
mismatch has length at least two. If its last letters were equal,
deleting that common letter would leave nonempty proper prefixes
with equal letter counts, contrary to irreducibility. Every $L_c$
preserves the last letter, so every $W_{n+1}$ does too. The expanded
last letters remain different. Finally, both $\varphi(U)$ and
$\varphi(V)$ start with $a$. Applying $W_n$ shows that both
expanded words start with $W_n(a)$, proving the lower bound.
The last-position discrepancy proves existence of the first one
and the strict upper bound in~\eqref{co:first-difference}.
\end{proof}

For the exhaustive mismatch enumeration $f$ from
Lemma~\ref{co:survivors}, put $\gamma_j=w_{f(j)}=(U_j,V_j)$ and set
\begin{equation}\label{co:interval-def}
 \begin{split}
 \ell_{n,j}&=H_n(f(j))+p_n(U_j,V_j),\\
 r_{n,j}&=H_n(f(j)+1)-1,\qquad
 I_{n,j}=[\ell_{n,j},r_{n,j}]\cap\Z.
 \end{split}
\end{equation}
These are the convex hulls of the symbolic discrepancies within the
corresponding expanded ancestor blocks. Internal coincidences may
remain inside them. The trimming uses equality of original letters.
Consequently both endpoints are true symbolic discrepancies, although
their coded digit differences may vanish when $d$ identifies letters.
An entire interval is also allowed to have zero numerical evaluation.

\begin{proposition}[Quantitative actual interval bounds]
\label{co:interval-bounds}
The intervals in~\eqref{co:interval-def} are nonempty for every
$n,j\ge0$, satisfy
$0<\ell_{n,0}$ and $r_{n,j}<\ell_{n,j+1}$, and cover every position
$i$ such that $d(u_{s_n+i})\ne d(u_i)$. Moreover:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item With $m_0=K_N+1$, for every $n\ge0$ and every $m\ge m_0$,
\begin{equation}\label{co:interval-density}
 \sum_{j=0}^{m}|I_{n,j}|\le\eta r_{n,m}.
\end{equation}
\item There is one $c>0$ such that, for all $n,j\ge0$,
\begin{equation}\label{co:gap-bounds}
 cs_n\le\ell_{n,0},\qquad
 cs_n\le\ell_{n,j+1}-r_{n,j}.
\end{equation}
\item For each fixed $j$ there is $C_j>0$ such that
\begin{equation}\label{co:endpoint-bound}
 r_{n,j}\le C_js_n\quad(n\ge0).
\end{equation}
\end{enumerate}
Finally, $s_n\to\infty$.
\end{proposition}
\begin{proof}
Each expanded ancestor has positive length. Therefore $H_n(0)=0$,
$H_n(k+1)>H_n(k)$, and $H_n(k)\ge k$. These boundaries partition
all positions of the infinite word into the actual expanded ancestor
blocks. Lemma~\ref{co:endpoints} makes every interval nonempty.

Suppose $d(u_{s_n+i})\ne d(u_i)$. Then $u_{s_n+i}\ne u_i$.
Choose the unique $k$ with $H_n(k)\le i<H_n(k+1)$. A coincidence
ancestor has identical expanded rows, so $w_k$ must be a mismatch.
Thus $k=f(j)$ for some $j$. Within this ancestor, all positions
before its first symbolic discrepancy have equal rows; hence
$\ell_{n,j}\le i\le r_{n,j}$, proving coverage.

For the density bound, let $k=f(m)+1$. The lengths of the first
$m+1$ trimmed intervals are at most the total future length of the
mismatch ancestors in $w[0,k)$, so
\begin{equation}\label{co:length-to-loss}
 \sum_{j=0}^{m}|I_{n,j}|\le M_{n+1}(w[0,k)),\qquad
 E_{n+1}(w[0,k))=r_{n,m}+1.
\end{equation}
The increasing enumeration satisfies $f(m)\ge m$. If $m\ge K_N+1$,
then $k\ge K_N$, and also $k\ge2$. Hence $r_{n,m}=H_n(k)-1\ge1$
for every $n$. Apply~\eqref{co:density-ready} with future depth
$n+1$ to obtain
\[
 2\sum_{j=0}^{m}|I_{n,j}|
 \le\eta(r_{n,m}+1)\le2\eta r_{n,m}.
\]
This proves~\eqref{co:interval-density} with a single threshold
$m_0$ valid at every future depth.

For the gaps,~\eqref{co:first-difference} and
$f(j+1)\ge f(j)+1$ give
\begin{equation}\label{co:raw-gaps}
 |W_n(a)|\le\ell_{n,0},\qquad
 |W_n(a)|\le\ell_{n,j+1}-r_{n,j}.
\end{equation}
Indeed, the next ancestor starts no earlier than $H_n(f(j)+1)$,
and its first discrepancy follows its common initial $W_n(a)$;
the preceding right endpoint is $H_n(f(j)+1)-1$.
By~\eqref{co:word-ratio},
\[
 s_n=|W_n(W_{N+1}(a))|
 \le C|W_{N+1}(a)|\,|W_n(a)|.
\]
Thus~\eqref{co:gap-bounds} holds with
$c=(C|W_{N+1}(a)|)^{-1}>0$. Since $|W_n(a)|\ge1$, the raw
inequalities also prove $\ell_{n,0}>0$ and strict ordering for all
$n$, including zero.

For a fixed $j$, the finite word
$X_j=\pi_1(w[0,f(j)+1))$ is independent of $n$. The nested prefixes
$W_h(a)$ and~\eqref{co:word-ratio} give
\[
 r_{n,j}+1=|W_{n+1}(X_j)|
 \le C|X_j|\,|W_{n+1}(a)|
 \le C|X_j|s_n.
\]
For example, $C_j=C|X_j|+1$ is a positive constant in
\eqref{co:endpoint-bound}. This is a bound for each fixed interval
index, exactly as needed below.

Finally $\varphi(a)=aR$ with $R\ne\varnothing$. Applying
$\varphi^h$ shows that $W_{h+1}(a)$ properly extends $W_h(a)$,
since the morphism is nonerasing. Therefore $|W_h(a)|\ge h+1$,
and~\eqref{co:shift-boundary} implies $s_n\to\infty$.
\end{proof}

Thus the first gap and every subsequent gap have two-sided bounds
at each fixed interval index:
\[
 cs_n\le\ell_{n,0}\le C_0s_n,\qquad
 cs_n\le\ell_{n,j+1}-r_{n,j}\le C_{j+1}s_n.
\]
The lower constant is uniform in $j$; the upper constants may depend
on the fixed index. This is the scale information used in the
arithmetic argument, without an additional index-uniform upper-gap
claim.

\subsection{Normalized contributions and the complete sparse witness}

For every constructed interval define its normalized contribution
\begin{equation}\label{co:D-def}
 D_{n,j}=\sum_{i\in I_{n,j}}
             \bigl(d(u_{s_n+i})-d(u_i)\bigr)\beta^{-(i+1)}.
\end{equation}

\begin{lemma}[Exact contribution of a trimmed interval]
\label{co:block-identity}
For every $n,j\ge0$,
\begin{equation}\label{co:block-eq}
 D_{n,j}=-t^{H_n(f(j))+1}Q_{n+1}(U_j,V_j).
\end{equation}
\end{lemma}
\begin{proof}
Put $H=H_n(f(j))$ and $L=|W_{n+1}(U_j)|=|W_{n+1}(V_j)|$.
The actual alignment gives
\[
 u_{H+q}=W_{n+1}(U_j)_q,\qquad
 u_{s_n+H+q}=W_{n+1}(V_j)_q\quad(0\le q<L).
\]
All terms before the first symbolic difference are zero after any
coding $d$. The right endpoint is the last position $H+L-1$ of
this very block. Thus restoring the deleted initial terms changes
nothing, and
\[
 \begin{split}
 D_{n,j}
 &=t^{H+1}\sum_{q=0}^{L-1}
       \bigl(d(W_{n+1}(V_j)_q)-d(W_{n+1}(U_j)_q)\bigr)t^q\\
 &=-t^{H+1}Q_{n+1}(U_j,V_j).
 \end{split}
\]
The sign records shifted digits minus original digits. The extra
factor $t$ records the exponent $-(i+1)$ in~\eqref{co:D-def}.
\end{proof}

\begin{proposition}[The actual sparse witness at a fixed base]
\label{co:sparse-witness}
For every nonconstant integer coding $d$, every fixed complex
$\beta$ with $|\beta|>1$, and every $\eta>0$, there are actual shifts
$s_n\to\infty$ and ordered nonempty finite intervals $I_{n,j}$
having all the coverage, density, gap, and fixed-index endpoint
properties of Proposition~\ref{co:interval-bounds}. There are also
fixed $j_0<j_1$ and one infinite set $\mathcal N$ such that
\[
 D_{n,j_0}\ne0\quad\hbox{and}\quad D_{n,j_1}\ne0
 \qquad(n\in\mathcal N).
\]
All structural interval properties hold for every $n\ge0$, and the
prefix-density threshold is independent of $n$.
\end{proposition}
\begin{proof}
After fixing $\beta$ and $\eta$, choose $N$ by
\eqref{co:choose-N}. Lemma~\ref{co:survivors} gives a fixed actual
type $\gamma_*$, two fixed occurrence indices $j_0<j_1$, and one
infinite set $\mathcal N$ on which $Q_{n+1}(\gamma_*)\ne0$.
Proposition~\ref{co:interval-bounds} supplies all the interval
properties of the resulting intervals. At the two selected indices,
\eqref{co:block-eq} has the same nonzero $Q$-factor and a nonzero
power of $t$. Hence both contributions are nonzero for every
$n\in\mathcal N$.
\end{proof}

This order of choices is part of the conclusion: the base and the
desired density are fixed first, then the depth $N$, then the
surviving actual type and its two occurrences. The interval indices
and infinite set may depend on the fixed base and density. They
supply the fixed-base criterion below; no common choice for all
bases is asserted.

\section{A fixed-base transcendence criterion}\label{sec:numbertheory}

This section proves the arithmetic implication needed for the main theorem.
The argument uses the two applications of the subspace theorem that underlie
\cite[Section~6]{KLOSW}, with all witnesses chosen for one fixed base. We use
the normalization of the main theorem throughout:
\[
 \alpha=\sum_{i=0}^{\infty}x_i\beta^{-i-1}.
\]
In particular, the contribution of a closed interval $[\ell,h]$ is
\begin{equation}\label{nt:block}
 D(s;\ell,h)
   =\sum_{i=\ell}^{h}(x_{s+i}-x_i)\beta^{-i-1}.
\end{equation}
The indices of the discrepancy intervals start at zero. No extra interval
at the origin is introduced.

\begin{theorem}[Fixed-base criterion]\label{nt:criterion}
Let $(x_i)_{i\ge0}$ be a bounded sequence of integers, and fix an algebraic
$\beta\in\mathbb C$ with $|\beta|>1$. Suppose that for every $\eta>0$ there
are nonnegative integers $s_n\to\infty$ and endpoints
$\ell_{n,j},h_{n,j}\in\mathbb N$ defining nonempty closed integer intervals
\[
 I_{n,j}=[\ell_{n,j},h_{n,j}]
 \quad(n,j\ge0),\qquad 0\le\ell_{n,j}\le h_{n,j},\qquad
 h_{n,j}<\ell_{n,j+1},
\]
with the following properties. Write
$D_{n,j}=D(s_n;\ell_{n,j},h_{n,j})$ and
$L_{n,j}=h_{n,j}-\ell_{n,j}+1$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item Every $i\ge0$ for which $x_{s_n+i}\ne x_i$ belongs to some $I_{n,j}$.
\item There exist $m_0,N_0\ge0$ such that
\[
 \sum_{j=0}^{m}L_{n,j}\le\eta h_{n,m}
 \qquad(n\ge N_0,\ m\ge m_0).
\]
\item There are $c>0$ and $N_1\ge0$ such that, for every $n\ge N_1$,
\[
 \ell_{n,0}\ge cs_n,\qquad
 \ell_{n,j+1}-h_{n,j}\ge cs_n\quad\hbox{for every }j\ge0.
\]
\item For each fixed $j$ there are $C_j>0$ and $N_j$ such that
$h_{n,j}\le C_js_n$ for $n\ge N_j$.
\item There are fixed indices $j_0<j_1$ and an infinite set
$\mathcal N_0\subseteq\mathbb N$ such that
$D_{n,j_0}\ne0$ and $D_{n,j_1}\ne0$ for every $n\in\mathcal N_0$.
\end{enumerate}
The shifts, intervals, constants, two indices, and common infinite set
may depend on the already fixed $\beta$ and on $\eta$.
Then $\sum_{i\ge0}x_i\beta^{-i-1}$ converges absolutely and its sum is
transcendental over $\mathbb Q$.
\end{theorem}

The fixed-index endpoint bound in (iv) will be used both for one marked
survivor and for the last nonzero coefficient of a relation. It explicitly
controls interval lengths; a bound on gaps alone would not supply that
control. We first establish the analytic and arithmetic estimates, then
prove the theorem.

\subsection{Exact prefixes and tails}

Choose an integer $B\ge0$ such that $|x_i|\le B$ for all $i$, and put
$q=|\beta|^{-1}<1$. Absolute convergence follows from
$|x_i\beta^{-i-1}|\le Bq^{i+1}$. Define
\[
 P_s=\sum_{i=0}^{s-1}x_i\beta^{s-i-1},
 \qquad \delta_{s,i}=x_{s+i}-x_i.
\]
The exponent in $P_s$ is nonnegative throughout its summation range.

\begin{lemma}[Exact discrepancy tails]\label{nt:tails}
Let $\alpha=\sum_{i\ge0}x_i\beta^{-i-1}$, and suppose the intervals satisfy
the ordering and coverage conditions of Theorem~\ref{nt:criterion}.
Then
\begin{equation}\label{nt:shift}
 \alpha(\beta^{s_n}-1)-P_{s_n}
   =\sum_{i=0}^{\infty}\delta_{s_n,i}\beta^{-i-1}.
\end{equation}
For $T=h_{n,m}$, one has
\begin{equation}\label{nt:truncate}
 \alpha(\beta^{s_n}-1)-P_{s_n}-\sum_{j=0}^{m}D_{n,j}
   =\sum_{i=T+1}^{\infty}\delta_{s_n,i}\beta^{-i-1},
\end{equation}
and consequently
\begin{equation}\label{nt:tail-estimate}
 \left|\alpha(\beta^{s_n}-1)-P_{s_n}-\sum_{j=0}^{m}D_{n,j}\right|
 \le \frac{2Bq^2}{1-q}\,q^T.
\end{equation}
Moreover,
\begin{equation}\label{nt:core-error}
 \left|\alpha(\beta^{s_n}-1)-P_{s_n}\right|
 \le \frac{2Bq}{1-q}\,q^{\ell_{n,0}}.
\end{equation}
If the first lower-gap bound in (iii) holds and $s_n\to\infty$, the
quantity on the left of \eqref{nt:core-error} tends to zero.
\end{lemma}

\begin{proof}
Multiplication of the absolutely convergent series by $\beta^{s_n}$ gives
\[
 \beta^{s_n}\alpha
   =P_{s_n}+\sum_{i=0}^{\infty}x_{s_n+i}\beta^{-i-1}.
\]
Subtracting $\alpha$ proves \eqref{nt:shift}. The intervals are disjoint.
Every position $i\le h_{n,m}$ with nonzero discrepancy lies in an interval
whose index is at most $m$: an interval of larger index starts strictly
after $h_{n,m}$. Thus
\[
 \sum_{j=0}^{m}D_{n,j}
   =\sum_{i=0}^{h_{n,m}}\delta_{s_n,i}\beta^{-i-1},
\]
which proves \eqref{nt:truncate}. Its first remaining position is $T+1$,
and the exponent of its first term is therefore $-(T+2)$. Since
$|\delta_{s,i}|\le2B$, summing the geometric majorant gives
\[
 \sum_{i=T+1}^{\infty}2Bq^{i+1}
   =\frac{2Bq^{T+2}}{1-q}.
\]
Coverage and ordering also imply $\delta_{s_n,i}=0$ for
$i<\ell_{n,0}$. Applying the same calculation to \eqref{nt:shift} gives
\eqref{nt:core-error}. Finally, $\ell_{n,0}\ge cs_n$ eventually implies
$\ell_{n,0}\to\infty$.
\end{proof}

\subsection{Places and relative heights}

Let $K$ be a number field. At a real place use the ordinary absolute value,
and at a complex place use the ordinary complex modulus, with one place
for each conjugate pair of embeddings. Write $\nu_v=1$ at a real place
and $\nu_v=2$ at a complex place. At a finite place corresponding to a
prime ideal $\mathfrak p$ of the ring of integers, use
$|z|_v=(\operatorname{N}\mathfrak p)^{-\operatorname{ord}_{\mathfrak p}(z)}$
and put $\nu_v=1$. These conventions give
\[
 \prod_v |z|_v^{\nu_v}=1\qquad(z\in K^\times).
\]
All heights below are relative to $K$. In particular, no exponent is
divided by $[K:\mathbb Q]$. For a nonzero vector $\mathbf z=(z_1,\ldots,z_d)$,
put
\begin{equation}\label{nt:height}
 H_K(\mathbf z)=\prod_v\left(\max_i|z_i|_v\right)^{\nu_v},
 \qquad H_{1,K}(z)=H_K(1,z)
                 =\prod_v\max(1,|z|_v)^{\nu_v}.
\end{equation}

Let $S$ be a finite set of finite places and
$\mathcal S=M_K^\infty\cup S$. Define
\[
 \mathcal O_S=\{z\in K:|z|_v\le1\text{ for every finite }v\notin S\},
 \quad
 \omega_S=[K:\mathbb Q]+|S|,
 \quad
 \mu_S(z)=\prod_{v\in\mathcal S}|z|_v^{\nu_v}.
\]
For an infinite place $w$, also set
\begin{equation}\label{nt:cofactor}
 R_{S,w}(z)=\prod_{\substack{v\in\mathcal S\\v\ne w}}|z|_v^{\nu_v},
 \qquad
 C_{S,w,k}(\mathbf z)
   =R_{S,w}(z_k)\prod_{i\ne k}\mu_S(z_i).
\end{equation}
These are products, so the definitions remain valid when the omitted
coordinate $z_k$ is zero. Their exact factorization is
\[
 C_{S,w,k}(\mathbf z)\,|z_k|_w^{\nu_w}
   =\prod_i\mu_S(z_i).
\]

We record the elementary height consequences used below. For a nonzero
$\mathbf z\in\mathcal O_S^d$,
\begin{equation}\label{nt:height-volume}
 H_K(\mathbf z)
 \le V_S(\mathbf z):=
       \prod_{v\in\mathcal S}\left(\max_i|z_i|_v\right)^{\nu_v}.
\end{equation}
Indeed, every omitted finite-place factor in the full height is at most
one. Equality is not required. For $z\in\mathcal O_S$,
\[
 H_{1,K}(z)=\prod_{v\in\mathcal S}\max(1,|z|_v)^{\nu_v},
 \qquad R_{S,w}(z)\le H_{1,K}(z).
\]
In particular, if $L\ge1$ and $|z|_v\le L$ for every $v\in\mathcal S$,
then $H_{1,K}(z)\le L^{\omega_S}$. For any $z\ne0$, the product formula
gives
\begin{equation}\label{nt:place-lower}
 H_{1,K}(z)^{-1}\le |z|_w^{\nu_w},
 \qquad H_{1,K}(z)^{-1}\le |z|_w.
\end{equation}
For the first inequality, bound all factors other than the $w$-factor
in the product formula by the corresponding factors of $H_{1,K}(z)$.
For the second, use the first when $|z|_w\le1$, and use
$H_{1,K}(z)\ge1$ when $|z|_w\ge1$.

\begin{lemma}[One rate for all coordinates]\label{nt:uniform}
Fix $\beta\in K^\times$ and the bounded integer sequence $(x_i)$.
There exist a finite set $S$ and a constant $\Lambda>0$, depending only
on this data and $K$, with the following properties. The base $\beta$ is
an $S$-unit; every $P_s$ and $D(s;\ell,h)$ belongs to $\mathcal O_S$; and,
for $0\le\ell\le h$ and $L=h-\ell+1$,
\begin{align}
 H_{1,K}(P_s)&\le e^{\Lambda s},&
 H_{1,K}\bigl(D(s;\ell,h)\bigr)&\le e^{\Lambda(h+1)},\notag\\
 \mu_S(\beta^s)&=1,&
 \mu_S\bigl(D(s;\ell,h)\bigr)&\le e^{\Lambda L}.
 \label{nt:uniform-estimates}
\end{align}
At any infinite place $w$, a nonzero block satisfies
\begin{equation}\label{nt:survivor}
 |D(s;\ell,h)|_w^{\nu_w}\ge e^{-\Lambda(h+1)}.
\end{equation}
If $s\le T$, $T\ge1$, and a finite family of blocks has right endpoints
at most $T$, then each of the nonzero vectors
\[
 \bigl(\beta^s,1,P_s,(D_j)_j\bigr),
 \qquad (D_j)_j
\]
has height at most $e^{2\Lambda T}$.
\end{lemma}

\begin{proof}
Take $S$ to contain all finite places with $|\beta|_v\ne1$, a finite
set. Thus $|\beta|_v=1$ outside $S$, so both $\beta$ and $\beta^{-1}$
are $S$-integers. Integer coefficients and the ultrametric inequality
then show directly that all the displayed coordinates are $S$-integers.
The product formula gives $\mu_S(\beta^s)=1$.

Here are explicit admissible constants. Put $D_0=2B+1$, and choose
$V\ge\max(1,D_0)$ such that
\[
 |\beta|_v\le V,\qquad |\beta^{-1}|_v\le V
 \qquad(v\in\mathcal S).
\]
There are only finitely many such places. Set
\begin{equation}\label{nt:rate}
 \kappa=1+2V,\qquad \Lambda=\omega_S\kappa.
\end{equation}
Every absolute value on $K$ satisfies $|z|_v\le|z|$ for $z\in\mathbb Z$,
by the triangle inequality applied to sums of ones and then to negatives.
Consequently both digit and discrepancy coefficients have absolute
value at most $D_0$ at every place.

For every integer $N\ge0$,
\[
 ND_0V^N\le e^{\kappa N},\qquad V^N\le e^{\kappa N}.
\]
For the first inequality, $N=0$ is immediate. If $N\ge1$, use
$N\le e^N$, $D_0\le V\le e^{NV}$, and $V^N\le e^{NV}$.
The second follows from $V\le e^\kappa$.
For $v\in\mathcal S$ it follows that
\[
 |P_s|_v\le sD_0V^s\le e^{\kappa s},
 \qquad
 |D(s;\ell,h)|_v
 \le LD_0V^{h+1}\le e^{\kappa(h+1)}.
\]
The scalar height formula proves the first two bounds in
\eqref{nt:uniform-estimates}. To obtain a bound depending on block
length rather than position, use the exact identity
\[
 \beta^{h+1}D(s;\ell,h)
   =\sum_{i=\ell}^{h}(x_{s+i}-x_i)\beta^{h-i}.
\]
Every exponent on the right lies between $0$ and $L-1$, so its absolute
value at a place of $\mathcal S$ is at most
$LD_0V^L\le e^{\kappa L}$. Since
$\mu_S(\beta^{h+1})=1$ and $\mu_S$ is multiplicative, this proves the
last bound in \eqref{nt:uniform-estimates}, also when the block is zero.
Equation~\eqref{nt:survivor} follows from \eqref{nt:place-lower}.

Finally, every coordinate of either indicated vector has absolute value
at most $e^{\kappa(T+1)}$ at each selected place. The vectors are
$S$-integral, and \eqref{nt:height-volume} bounds their heights by
$e^{\Lambda(T+1)}\le e^{2\Lambda T}$. This rate does not depend on the
number of coordinates.
\end{proof}

\subsection{The precise subspace-theorem input}

We use the following algebraic-coefficient form of the
$S$-adic subspace theorem \cite{SchmidtST,Schlickewei}. Its
one-distinguished-form specialization is also the input in
\cite[Theorem~2.1]{KLOSW}. The places and heights in the statement below
have the relative normalization \eqref{nt:height}.

\begin{theorem}[Subspace theorem over an algebraic extension]\label{nt:subspace}
Let $K$ be a number field, let $F/K$ be an algebraic field extension,
and let $d\ge2$. Let $\mathcal T$ be a finite set of places of $K$.
For every $v\in\mathcal T$, choose an absolute value
$|\cdot|_{\widetilde v}$ on $F$ whose restriction to $K$ is
$|\cdot|_v$, and choose $F$-linearly independent forms
$L_{v,1},\ldots,L_{v,d}$ on $F^d$.
For every $\varepsilon>0$, the nonzero vectors $\mathbf z\in K^d$
satisfying
\begin{equation}\label{nt:subspace-product}
 \prod_{v\in\mathcal T}
 \left(
   \prod_{i=1}^{d}
   \frac{|L_{v,i}(\mathbf z)|_{\widetilde v}}
        {\max_j|z_j|_v}
 \right)^{\nu_v}
 \le H_K(\mathbf z)^{-d-\varepsilon}
\end{equation}
belong to a finite union of proper $K$-linear subspaces of $K^d$.
\end{theorem}

The vectors in this theorem are over $K$, while the coefficients of
the forms may lie in $F$. Its conclusion is a cover by subspaces over
$K$. We will use exactly this distinction.

\begin{corollary}[One distinguished form]\label{nt:one-form}
Suppose $K\subseteq F$ are number fields with compatible embeddings
in $\mathbb C$, and let $w$ be the infinite place induced on $K$.
Let $S$ be a finite set of finite places, let $d\ge2$, and let
$L\in F[X_1,\ldots,X_d]$ be a linear form whose coefficient of $X_k$
is nonzero. For $\varepsilon>0$, the nonzero vectors
$\mathbf z\in\mathcal O_S^d$ satisfying
\begin{equation}\label{nt:affine-bound}
 |L(\mathbf z)|^{\nu_w}C_{S,w,k}(\mathbf z)
   \le H_K(\mathbf z)^{-\varepsilon}
\end{equation}
belong to finitely many proper $K$-linear subspaces. Here
$|L(\mathbf z)|$ is the complex modulus in the specified embedding of
$F$. In particular, if such vectors are indexed by an infinite set
of natural numbers, a fixed nonzero $K$-coefficient linear relation
holds on an infinite subset of that same set.
\end{corollary}

\begin{proof}
Use $\mathcal T=\mathcal S$. At $w$, extend the absolute value using the
specified embedding of $F$; compatibility of the embeddings gives its
required restriction to $K$. Every other selected place has an extension
to the finite extension $F/K$. At $w$, replace the $k$th coordinate form
by $L$ and retain all other coordinate forms. At every other place use
all coordinate forms. The determinant of the replaced system, up to
sign, is the coefficient of $X_k$ in $L$, so all these systems are
linearly independent.

The product on the left of \eqref{nt:subspace-product} is exactly
\[
 \frac{|L(\mathbf z)|^{\nu_w}C_{S,w,k}(\mathbf z)}
      {V_S(\mathbf z)^d}.
\]
The denominator is positive because $\mathbf z\ne0$. By
\eqref{nt:height-volume} and \eqref{nt:affine-bound}, this is at most
$H_K(\mathbf z)^{-d-\varepsilon}$. Theorem~\ref{nt:subspace} applies.
One subspace in the resulting finite cover contains infinitely many
of the indexed vectors. A proper subspace of $K^d$ is contained in
the kernel of a nonzero $K$-linear functional, giving the asserted
fixed relation. This extraction preserves every condition already
imposed on the index set.
\end{proof}

In particular, no coordinatewise nonvanishing assumption is needed
in Corollary~\ref{nt:one-form}. The distinguished form itself may
vanish. The product definition in \eqref{nt:cofactor} also allows a
zero prefix coordinate without division by it.

\subsection{A direct gap argument for fixed number-field relations}

We next prove the relation-splitting statement actually needed by the
two subspace-theorem applications. Its coefficients are arbitrary
fixed elements of a number field; no integrality assumption on those
coefficients is made.

\begin{lemma}[A scalar gap bound]\label{nt:gap-zero}
Let $w$ be an infinite place of $K$, let $\beta\in K^\times$, and
let $g\ge0$ be an integer. Suppose $z\in\mathcal O_S$, $L\ge1$,
\[
 |z|_v\le L\quad(v\in\mathcal S),\qquad
 |\beta^g z|_w\le L,\qquad
 L^{\omega_S+1}<|\beta|_w^g.
\]
Then $z=0$.
\end{lemma}

\begin{proof}
If $z\ne0$, the local bounds and \eqref{nt:place-lower} give
$H_{1,K}(z)\le L^{\omega_S}$ and
$|z|_w\ge H_{1,K}(z)^{-1}$. Hence
\[
 |\beta|_w^g
 \le L H_{1,K}(z)\le L^{\omega_S+1},
\]
contrary to the strict gap inequality.
\end{proof}

\begin{lemma}[Splitting a fixed relation]\label{nt:split}
Let $K\subseteq\mathbb C$ be a number field containing $\beta$, with
$|\beta|>1$. Suppose $s_n\to\infty$ and the ordered intervals satisfy
(iii) and (iv) of Theorem~\ref{nt:criterion}. Let $J\subseteq\mathbb N$
be finite, and let $a,b,c$ and $e_j$ $(j\in J)$ be fixed elements of $K$.
If, on one infinite set $\mathcal N$,
all $D_{n,j}$ $(j\in J)$ are nonzero and
\begin{equation}\label{nt:split-relation}
 a\beta^{s_n}+b+cP_{s_n}+\sum_{j\in J}e_jD_{n,j}=0,
\end{equation}
then $e_j=0$ for every $j\in J$.
\end{lemma}

\begin{proof}
Suppose some $e_j$ is nonzero, and choose the largest such index $j$.
This index is fixed. Let $w$ be the infinite place induced by the
given embedding $K\subseteq\mathbb C$, so $|\beta|_w=|\beta|>1$.
For all sufficiently large $n$, define cuts
$r_n,g_n\ge0$ by
\[
 (r_n,g_n)=
 \begin{cases}
   (0,\ell_{n,0}+1),&j=0,\\
   (h_{n,j-1}+1,\ell_{n,j}-h_{n,j-1}),&j>0.
 \end{cases}
\]
With the lower-gap constant $c_0>0$ from (iii), they satisfy
\begin{equation}\label{nt:cuts}
 r_n+g_n=\ell_{n,j}+1,\qquad g_n\ge c_0s_n,\qquad
 h_{n,i}+1\le r_n\quad(i<j).
\end{equation}
Choose a finite set $S$ containing the nonunit places of $\beta$
and all finite places where one of the fixed $e_i$ fails to be integral.
Such a set is finite, since there are only finitely many coefficients
and each has a denominator supported at finitely many prime ideals.
This auxiliary set belongs to the present gap argument; choosing it
does not change any earlier density parameter.
Then
\[
 z_n=\beta^{r_n}e_jD_{n,j}
\]
belongs to $\mathcal O_S$ and is nonzero for $n\in\mathcal N$.
The coefficients $a,b,c$ need not be integral outside $S$.
They will only enter bounds at the finitely many selected places.

Choose $U\ge1$ bounding $|a|_v,|b|_v,|c|_v$ and all $|e_i|_v$
for $v\in\mathcal S$. With $D_0=2B+1$, all digit and discrepancy
coefficients are bounded by $D_0$ at every place. By (iv) and
$s_n\ge1$ eventually, there is a fixed $P>0$ such that
\[
 h_{n,j}+1\le Ps_n
\]
eventually; one can take $P=C_j+1$. Every interval of index at most
$j$ then has at most $Ps_n$ terms. Set
\begin{equation}\label{nt:gap-constant}
 M=2U+UD_0+(|J|+1)UPD_0.
\end{equation}
In particular $M\ge1$.

If $|\beta|_v\ge1$, all exponents in
\[
 \beta^{r_n}D_{n,j}
   =\sum_{i=\ell_{n,j}}^{h_{n,j}}
        \delta_{s_n,i}\beta^{r_n-i-1}
\]
are nonpositive, by \eqref{nt:cuts}. Therefore
$|z_n|_v\le UPD_0s_n$. The same bound holds for
$|\beta^{g_n}z_n|_v$, since $r_n+g_n=\ell_{n,j}+1$.
In particular it holds at the specified expanding place $w$.

If $|\beta|_v\le1$, use \eqref{nt:split-relation} instead:
\[
 z_n=-\beta^{r_n}(a\beta^{s_n}+b+cP_{s_n})
     -\sum_{\substack{i\in J\\i\ne j}}
          \beta^{r_n}e_iD_{n,i}.
\]
Terms with $i>j$ have zero coefficient. For $i<j$, all exponents
in $\beta^{r_n}D_{n,i}$ are nonnegative, again by \eqref{nt:cuts}.
Thus the sum of these earlier terms has absolute value at most
$|J|UPD_0s_n$. The prefix polynomial has $s_n$ terms with nonnegative
exponents, so the scaled core has absolute value at most
$2U+UD_0s_n\le(2U+UD_0)s_n$. We have proved, at every selected place,
\[
 |z_n|_v\le Ms_n,
 \qquad |\beta^{g_n}z_n|_w\le Ms_n.
\]

Since $g_n\ge c_0s_n$ and $s_n\to\infty$,
\[
 (Ms_n)^{\omega_S+1}<|\beta|_w^{g_n}
\]
eventually: after taking logarithms, this follows from
$\log s_n/s_n\to0$ and $c_0\log|\beta|_w>0$.
Choose $n\in\mathcal N$ beyond all the finitely many thresholds.
Lemma~\ref{nt:gap-zero}, with $L=Ms_n$, gives $z_n=0$, a contradiction.
\end{proof}

This proof uses the upper bound only for a fixed index, chosen after
the relation coefficients are fixed. It treats the first interval
using its first gap and treats every later interval using the preceding
gap. Its conclusion concerns evaluated field elements directly;
no assertion about a formally nonzero Laurent polynomial is required.

\subsection{Selection and the two applications}

\begin{lemma}[Choosing a finite nonzero support]\label{nt:selection}
Fix $\Lambda,r>0$ and a witness for a density $\eta$ satisfying
$\Lambda\eta\le r$. Then there are a fixed $m\ge0$, a fixed set
$J\subseteq\{0,\ldots,m\}$, a marked index $k\in J$, and an infinite
set $\mathcal N\subseteq\mathbb N$ such that $|J|\ge2$ and, for
$n\in\mathcal N$,
\[
 J=\{j\le m:D_{n,j}\ne0\}.
\]
Writing $T_n=h_{n,m}$, one also has, for all sufficiently large $n$,
\begin{equation}\label{nt:selection-bounds}
 s_n\le T_n,\qquad
 \Lambda s_n\le rT_n,\qquad
 \Lambda(h_{n,k}+1)\le rT_n,\qquad
 \Lambda\sum_{j\in J}L_{n,j}\le rT_n.
\end{equation}
In particular $T_n\to\infty$.
\end{lemma}

\begin{proof}
First choose the two indices $j_0<j_1$ and their common infinite set
from (v), and put $k=j_0$. Obtain $C>0$ with
$h_{n,k}\le Cs_n$ eventually, and obtain the density threshold $m_0$.
Let $c_0>0$ be the lower-gap constant and put
\[
 R=\max\left(1,\frac{\Lambda(C+1)}r\right).
\]
Choose $m\ge\max(j_1,m_0)$ so large that $mc_0\ge R$.
An induction using the lower gaps gives
$h_{n,m}\ge mc_0s_n$ eventually; it is enough to start with
$h_{n,0}\ge0$. Thus $T_n\ge Rs_n$ eventually.
Since $s_n\ge1$ eventually,
\[
 h_{n,k}+1\le(C+1)s_n,\qquad
 \Lambda(C+1)s_n\le rT_n.
\]
These inequalities imply the first three bounds in
\eqref{nt:selection-bounds}.

There are finitely many possible subsets
$\{j\le m:D_{n,j}\ne0\}$ of $\{0,\ldots,m\}$. On an infinite subset
$\mathcal N$ of the already selected common set, one of them, denoted
$J$, is constant. It contains both $j_0$ and $j_1$, so $|J|\ge2$.
For all sufficiently large $n$, condition (ii) gives
\[
 \Lambda\sum_{j\in J}L_{n,j}
 \le\Lambda\sum_{j=0}^{m}L_{n,j}
 \le\Lambda\eta T_n\le rT_n.
\]
This proves the last bound. The proof chooses the two survivors
before $m$, and fixes the support only after $m$ has been chosen.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{nt:criterion}]
The analytic estimates above give an actual absolutely convergent sum
$\alpha$. Suppose, for a contradiction, that $\alpha$ is algebraic over
$\mathbb Q$. Set
\[
 K=\mathbb Q(\beta)\subseteq\mathbb C,\qquad
 F=K(\alpha)\subseteq\mathbb C,
\]
with their inclusion embeddings. Algebraicity of $\beta$ makes $K$
a number field. Algebraicity of $\alpha$ over $\mathbb Q$ implies
algebraicity over $K$, so $F/K$ is finite and $F$ is a number field.
Only this finite extension is used for coefficients of forms.

Apply Lemma~\ref{nt:uniform} over $K$ to fix $S$ and $\Lambda$.
They depend on the base and digit bound, not on any interval witness.
Now choose
\begin{equation}\label{nt:choice}
 r=\frac{\log|\beta|}{4}>0,\qquad
 \varepsilon=\frac r{2\Lambda}>0,\qquad
 \eta=\min\left(\frac14,\frac r{2\Lambda}\right)>0.
\end{equation}
In particular $\Lambda\eta\le r$. Obtain a witness at this density,
and apply Lemma~\ref{nt:selection} to choose the two surviving
indices, a sufficiently large prefix, and finally the fixed nonzero
support $J$ on an infinite set $\mathcal N$. All subsequent passages
to infinite subsets will remain inside $\mathcal N$. Write
$P_n=P_{s_n}$ and $T_n=h_{n,m}$.

On $\mathcal N$, the discarded blocks of this prefix have value zero.
Thus $\sum_{j\in J}D_{n,j}=\sum_{j=0}^{m}D_{n,j}$, and
\eqref{nt:truncate} becomes
\begin{equation}\label{nt:selected-tail}
 \alpha(\beta^{s_n}-1)-P_n-\sum_{j\in J}D_{n,j}
   =\mathcal R_n,\qquad
 |\mathcal R_n|\le M_\beta e^{-4rT_n},
 \quad M_\beta=\frac{2Bq^2}{1-q}.
\end{equation}
Since $T_n\to\infty$, the bound is eventually at most $e^{-3rT_n}$.
For example it suffices that
$T_n\ge r^{-1}\log\max(1,M_\beta)$. Discard finitely many indices so
that this bound and \eqref{nt:selection-bounds} hold.

\paragraph{First application.}
Use the vector and linear form
\[
 \mathbf X_n=(\beta^{s_n},1,P_n,(D_{n,j})_{j\in J}),\qquad
 L(X_0,X_1,X_2,(Y_j))
    =\alpha X_0-\alpha X_1-X_2-\sum_{j\in J}Y_j .
\]
The vector is nonzero and $S$-integral; its dimension is $|J|+3$.
The form has coefficients in $F$ and coefficient $-1$ at the prefix
coordinate. At the selected infinite place $w$ its absolute value
is $|\mathcal R_n|\le e^{-3rT_n}$. The cofactor obtained by omitting
the prefix at $w$ satisfies
\begin{align}
 C_{S,w,2}(\mathbf X_n)
 &=R_{S,w}(P_n)\,\mu_S(\beta^{s_n})\,\mu_S(1)
       \prod_{j\in J}\mu_S(D_{n,j})\notag\\
 &\le e^{\Lambda s_n}
       e^{\Lambda\sum_{j\in J}L_{n,j}}
 \le e^{2rT_n}.
 \label{nt:first-cofactor}
\end{align}
This calculation is valid even if $P_n=0$.
Lemma~\ref{nt:uniform} also gives
\begin{equation}\label{nt:vector-heights}
 H_K(\mathbf X_n)\le e^{2\Lambda T_n},\qquad
 H_K((D_{n,j})_{j\in J})\le e^{2\Lambda T_n}.
\end{equation}
Both vectors are nonzero, the second because every retained block
is nonzero.

Since $0\le |L(\mathbf X_n)|\le e^{-3rT_n}\le1$ and
$\nu_w\in\{1,2\}$, we have
\begin{equation}\label{nt:first-approximation}
 |L(\mathbf X_n)|^{\nu_w}C_{S,w,2}(\mathbf X_n)
 \le e^{-rT_n}
 \le H_K(\mathbf X_n)^{-\varepsilon}.
\end{equation}
The last inequality uses \eqref{nt:choice} and the first bound in
\eqref{nt:vector-heights}, with a negative exponent. Apply
Corollary~\ref{nt:one-form}. On an infinite subset
$\mathcal N_1\subseteq\mathcal N$ it supplies a fixed nonzero
coefficient vector over $K$ such that
\begin{equation}\label{nt:first-relation}
 a\beta^{s_n}+b+cP_n+\sum_{j\in J}e_jD_{n,j}=0
 \qquad(n\in\mathcal N_1).
\end{equation}
All retained blocks are still nonzero there.
Lemma~\ref{nt:split} forces $e_j=0$ for every $j\in J$.

Put $E_n=\alpha(\beta^{s_n}-1)-P_n$. By
\eqref{nt:core-error}, $E_n\to0$. The remaining relation is equivalent to
\[
 (a+c\alpha)\beta^{s_n}+(b-c\alpha)=cE_n
 \qquad(n\in\mathcal N_1).
\]
Divide by $\beta^{s_n}$ and let $n\to\infty$ through
$\mathcal N_1$. Since $\beta^{-s_n}\to0$, this gives
$a+c\alpha=0$. Returning to the unscaled identity then gives
$b-c\alpha=0$. If $c=0$, both $a$ and $b$ would be zero, contradicting
the nonzero coefficient vector. Hence $c\ne0$, and the exact identity
on $\mathcal N_1$ yields
\begin{equation}\label{nt:core-removed}
 E_n=0,\qquad
 \alpha=-a/c\in K,\qquad
 \sum_{j\in J}D_{n,j}=-\mathcal R_n
 \quad(n\in\mathcal N_1).
\end{equation}

\paragraph{Second application.}
Use
\[
 \mathbf Y_n=(D_{n,j})_{j\in J},\qquad M((Y_j)_{j\in J})=\sum_{j\in J}Y_j,
\]
and distinguish the marked coordinate $k=j_0$. The dimension is at
least two, and the coefficient of $Y_k$ is $1$. We may keep the same
finite extension $F/K$ and compatible embeddings. By
\eqref{nt:core-removed},
$|M(\mathbf Y_n)|=|\mathcal R_n|\le e^{-3rT_n}$.
The marked coordinate has the lower bound
\[
 |D_{n,k}|_w^{\nu_w}
 \ge e^{-\Lambda(h_{n,k}+1)}
 \ge e^{-rT_n},
\]
by \eqref{nt:survivor} and \eqref{nt:selection-bounds}.
The cofactor identity in \eqref{nt:cofactor} therefore gives
\begin{equation}\label{nt:second-cofactor}
 C_{S,w,k}(\mathbf Y_n)
 =\frac{\prod_{j\in J}\mu_S(D_{n,j})}{|D_{n,k}|_w^{\nu_w}}
 \le e^{2rT_n}.
\end{equation}
The division is legitimate because this same marked block is nonzero
throughout $\mathcal N_1$. The second height bound in
\eqref{nt:vector-heights} now implies, with the same positive
$\varepsilon$,
\[
 |M(\mathbf Y_n)|^{\nu_w}C_{S,w,k}(\mathbf Y_n)
 \le e^{-rT_n}\le H_K(\mathbf Y_n)^{-\varepsilon}.
\]
A second application of Corollary~\ref{nt:one-form} produces a fixed
nonzero vector $(f_j)_{j\in J}\in K^J$ and an infinite
$\mathcal N_2\subseteq\mathcal N_1$ such that
\[
 \sum_{j\in J}f_jD_{n,j}=0\qquad(n\in\mathcal N_2).
\]
Apply Lemma~\ref{nt:split} with $a=b=c=0$. It forces every $f_j$
to be zero, a contradiction. Therefore $\alpha$ is transcendental.
\end{proof}

\begin{remark}[Normalization and the scope of the witnesses]\label{nt:normalization}
Multiplication by the nonzero algebraic number $\beta$ converts the
normalized series to $\sum_{i\ge0}x_i\beta^{-i}$ and converts every
block in \eqref{nt:block} to the corresponding sum with exponent $-i$.
It preserves both transcendence of the represented value and
nonvanishing of each block. The preceding proof itself uses only
the normalized convention.

The order of choices is fixed base and arithmetic control, then density,
then the two simultaneous survivors, then the finite interval prefix,
and finally its exact nonzero support. The infinite sets used in the
two subspace-theorem applications are nested within that support set.
The argument makes no selection simultaneously for different bases and
does not establish a uniform-witness strong-echo property.
\end{remark}

\section{Completion of the proof and scope}
\label{sec:completion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:prefix-limit} gives the unique specified word $u$;
Lemma~\ref{lem:absolute-convergence} gives absolute convergence of
\eqref{eq:main-series}. Fix a nonconstant $d:A\to\mathbb Z$ and an
algebraic $\beta\in\mathbb C$ with $|\beta|>1$. The integer sequence
$x_i=d(u_i)$ is bounded because $A$ is finite.

For each $\eta>0$, Proposition~\ref{co:sparse-witness} supplies the
shifts and actual discrepancy intervals required in
Theorem~\ref{nt:criterion}. To compare notation, its right endpoint
$r_{n,j}$ is the endpoint $h_{n,j}$ in that theorem, and its
$D_{n,j}$ uses the identical exponent $-(i+1)$ and sign
$x_{s_n+i}-x_i$. Coverage holds for all nonzero coded differences,
the density threshold is independent of $n$, the lower gap constant
works for the first gap and every subsequent gap, and the upper
endpoint bound holds for each fixed index. The two selected interval
values are nonzero on one common infinite set. All these witnesses
were selected after $\beta$ was fixed.

Theorem~\ref{nt:criterion} therefore proves that
$\sum_{i\ge0}d(u_i)\beta^{-(i+1)}$ is transcendental over $\mathbb Q$.
No property of $\beta$ beyond algebraicity and $|\beta|>1$ has been
used; nonconstancy was the only restriction on the coding.
\end{proof}

\subsection{Questions beyond the theorem}
The uniform-witness question in \cite[Section~8]{KLOSW} is a different
statement. In Definition~6.1 there, the shifts and interval arrays
are selected for a density requirement before the algebraic base is
quantified. Its printed non-vanishing condition asks, for each base,
for two fixed interval indices whose values are nonzero at every
level. Our argument selects a surviving type and an infinite set of
levels for an already fixed base. It neither constructs the uniform
arrays of that definition nor proves the printed strong-echoing
property. The transcendence conclusion of Theorem~\ref{thm:main}
does not identify these two witness requirements.

Nonperiodic directives require further control. The present proof
uses a single substitution, a finite closed family for its specified
return, and uniform comparisons of the lengths of its iterates.
These facts have not been established here for an arbitrary
nonperiodic directive. The conditional nonperiodic results of
\cite{SeoSteiner} provide a separate framework with their own
recurrence and compact-tiling hypotheses. We formulate no claim
about the current status of all versions of either question.

\section*{Acknowledgments}
We acknowledge the work on Arnoux--Rauzy words, Pisot substitutions,
balanced pairs, tiling coincidences, and Diophantine approximation
cited in this paper, and the formal libraries used at the revisions
recorded below. OpenAI ChatGPT was used to assist with proof checking,
formalization, source verification, and manuscript preparation.

\appendix
\section{Scope and identity of the formal verification}
\label{app:formalization}

The exact main statement is defined by \texttt{MainStatement} in
\texttt{Target.lean}. Its proof is
\begin{center}\small
\path{Papers.periodic_ar_algebraic_transcendence.periodic_ar_transcendence}.
\end{center}
The quantifiers range over arbitrary finite alphabets with at least
two letters, a covering list written as \texttt{a :: tail}, its
specified prefix-limit word, arbitrary nonconstant integer codings,
and complex numbers algebraic over $\mathbb Q$ with norm greater
than one. The conclusion contains both absolute summability and
transcendence of the series with exponent $-(j+1)$.
The apparently separate predicate describing the word is discharged
by the existence and uniqueness proof in \texttt{Limit.lean}; it
does not impose an unproved existence assumption.

The locked main theorem and the sufficient interfaces used in its
proof have been formalized in Lean~4.36.0. The frozen proof export
passed checking by Lean's kernel and independent replay by Nanoda.
Its transitive axiom set is exactly
\[
 \{\texttt{propext},\ \texttt{Classical.choice},\ \texttt{Quot.sound}\}.
\]
There is no \texttt{sorry} or \texttt{megatheorem} dependency in that
proof closure. These statements refer to the original acceptance
logs in \path{Periodic-AR-Formalization-Verification.zip}, whose
archive and source hashes were checked against
\path{Periodic-AR-Final-Status.json} for this revision.
They do not assert that every auxiliary statement discussed in the
paper has been formalized separately in its most general possible
form. In particular, the specified-prefix construction is not a
formalization of the general two-way balanced-pair criterion.

The source archive is \path{Periodic-AR-Lean436.zip}, with SHA-256
\begin{center}\scriptsize
\path{ca669145108595bd2825c435051ba98eb51dc31bcd0552190183780c16706f06}.
\end{center}
Its fixed dependency revisions are
\begin{center}\small
\begin{tabular}{@{}ll@{}}
PaperLib & \texttt{6fbdced1be1cb1154052f19f5ca64052e32dc819}\\
Mathlib & \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}\\
TauCeti & \texttt{d91980bdc255e6e50506be147ad9bcb88eb9fcc0}.
\end{tabular}
\end{center}
The full dependency lock and the identities of the checker binaries
are retained in the accompanying verification records.
The proof uses the established number-field Subspace Theorem from
the pinned PaperLib source. The finite-word, interval, and gap
arguments in the present text follow the local sufficient lemmas
actually used by the main theorem. The separate correspondence table
gives theorem numbers, exact declarations, reusable inputs, and
differences from the earlier manuscript route.

This paper describes the unchanged frozen proof. The public
verification package's \texttt{formalization.yaml} identifies the
repository manuscript by its exact source hash. Theorem~\ref{thm:main}
is unchanged in this submission edition. The verification metadata
continues to identify that fixed repository source. No new Lean
build or proof replay was performed for this edition.
The original receipts do not report a native \texttt{lake build},
remote continuous integration, maintainer review, or public-source
intake as successful. Mechanical replay is not human peer review,
and no submission or publication is asserted here.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}